\documentclass[11pt,reqno]{amsart}

\usepackage[numbers]{natbib}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{microtype}
\usepackage{needspace}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{hyperref}
\usepackage[margin=1.03in,headheight=14pt]{geometry}

\hypersetup{
    pdftitle={Fooling Polynomial Thresholds Jointly},
    pdfauthor={Ren Asagiri and Bo Chen},
    hidelinks
}

\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\wt}{\widetilde}
\newcommand{\R}{\mathbb{R}}
\DeclareMathOperator*{\E}{{\mathbb{E}}}
\DeclareMathOperator*{\Var}{Var}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\op}{op}

\title{Fooling Polynomial Thresholds Jointly}
\author[]{Ren Asagiri}
\author[]{Bo Chen}
\makeatletter
\renewcommand{\@setauthors}{\begingroup
  \trivlist
  \centering\normalfont\normalsize
  \@topsep26\p@\relax
  \advance\@topsep by -\baselineskip
  \item\relax
  \makebox[12em]{\scshape Ren Asagiri}\hspace{2em}\makebox[12em]{\scshape Bo Chen}\\
  \makebox[12em]{\footnotesize Stanford University}\hspace{2em}\makebox[12em]{\footnotesize University of Hong Kong}
  \endtrivlist
  \endgroup
}
\makeatother
\date{}

\begin{document}
\raggedbottom

\begin{abstract}
We prove that $\Theta_d(M^2/\varepsilon^2)$-wise independence is
necessary and sufficient to $\varepsilon$-fool every Boolean function
of $M$ degree-$d$ polynomial thresholds on the Boolean cube.
Under $K$-wise uniformity, the worst-case total variation error of the
joint sign distribution (counting zero as a third sign) lies between
$c\min\{1, dM/\sqrt K\}$ and $\min\{1, C^d M/\sqrt K\}$ for absolute
constants $c,C>0$, with the lower bound achieved on $K+1$ bits without
zeros.

The same $C^d M/\sqrt K$ upper bound holds for laws matching
standard Gaussian mixed moments through total degree $K$, while a
lower bound of order $\min\{1, dM/\sqrt K\}$ holds even for $K$-wise
independent standard Gaussians with density bounded above and below by
positive constants. For $M=1$ we settle the
bounded-independence conjecture of Barak, Gopalan, H{\aa}stad, Meka,
Raghavendra and Steurer with the optimal exponent of $1/\varepsilon$,
and prove their conjecture on squared distance to the unit interval.

The proof on the cube constructs one polynomial vector for all $3^M$
patterns. A single sum of squares of degree at most $2k$ bounds its
pointwise $\ell_1$ error and has mean at most $C^d M/\sqrt k$.
We combine simultaneous derivative bounds from average sensitivity
with a decomposition of a signed Walsh kernel by first disagreement.

\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

How much independence suffices to fool every Boolean function of
$M$ polynomial threshold functions (PTFs) on the same bits?
Even exact agreement on each threshold separately gives no such
guarantee. If $X$ is uniform subject to $X_1X_2X_3X_4=1$, then
$X_1X_2$ and $X_3X_4$ are uniform signs that agree with probability
one, compared with $1/2$ under full independence.

For halfspaces, Cao and Xiao~\cite{CX} proved that the optimal order
for error $\varepsilon$ is $\Theta(M^2/\varepsilon^2)$. We prove
that the same order is optimal at every fixed degree.
Already for $M=1$, this gives the optimal exponent of $1/\varepsilon$
for the problem posed by Diakonikolas et al.~\cite{DGJSV} and studied
for quadratics by Diakonikolas, Kane and Nelson~\cite{DKN}. Our upper
bound controls the joint ternary sign distribution, including zeros.

\subsection{Optimal bounded independence and interval invariance}

Let $\mu$ be uniform on $\{-1,1\}^n$. A law $\nu$ is \emph{$K$-wise uniform}
if its marginal on every set of at most $K$ coordinates is uniform.
For real polynomials $P_1,\ldots,P_M$ of degree at most $d$, write
\[
 \sigma(x)=(\sgn P_1(x),\ldots,\sgn P_M(x))\in\Omega=\{-1,0,1\}^M,
 \qquad \sgn(0)=0.
\]
Let $\mathcal D_d(M,K)$ be the supremum of
$d_{\TV}(\sigma_\#\nu,\sigma_\#\mu)$ over all dimensions, such polynomials
and $K$-wise uniform laws. Here $\sigma_\#\rho$ is the joint sign
distribution under $\rho$, and $d_{\TV}(\alpha,\beta)=
\sup_B|\alpha(B)-\beta(B)|$.

\begin{theorem}[Joint polynomial threshold functions]\label{thm:tv}
There are absolute constants $c,C>0$ such that for all integers $d,M,K\ge1$,
\[
 c\min\left\{1,\frac{dM}{\sqrt K}\right\}
 \le \mathcal D_d(M,K)
 \le \min\left\{1,\frac{C^d M}{\sqrt K}\right\}.
\]
The lower bound holds on $K+1$ bits with no zeros among the $P_i$.
\end{theorem}

Thus for $0<\varepsilon<c$ the optimal order is
$\Theta_d(M^2/\varepsilon^2)$. The factor $d$
in the lower bound comes from grouping up to $d$ parallel cuts of the parity
construction of Cao and Xiao~\cite[Section~6]{CX} into a single
polynomial. For $d=2$ homogeneous forms on $K+2$ bits suffice
(Section~\ref{sec:lower}).

\Needspace{5\baselineskip}
For $M=1$ the theorem proves Conjecture~5.13 of Barak et al.~\cite{BGHMRS},
since a binary sign expectation changes by at most twice the total
variation distance. As they observed, this implies Conjecture~5.14
on squared distance to $[0,1]$. We prove the following quantitative
version in Section~\ref{sec:interval}. Write $\rho(g)=\int g\,d\rho$ and
$\zeta(t)=\operatorname{dist}(t,[0,1])^2$.

\begin{theorem}[Interval invariance]\label{cor:interval}
If $\nu$ is $K$-wise uniform, $\deg P\le d$ and $K\ge2d$, then
\[
 \left|\sqrt{\mu(\zeta\circ P)}-\sqrt{\nu(\zeta\circ P)}\right|
       \le \sqrt{\mathcal D_d(1,K)} .
\]
For every $\varepsilon>0$ and $K\ge\max\{2d,C^d/\varepsilon^2\}$, this gives
$\nu(\zeta\circ P)\le\varepsilon/4\ \Longrightarrow\
\mu(\zeta\circ P)\le\varepsilon$.
\end{theorem}

\subsection{A common sum-of-squares certificate}

Bazzi's duality~\cite{Bazzi,DGJSV} gives sandwiching polynomials
for each event $B\subseteq\Omega$ separately. We construct one
polynomial vector $p$ of degree at most $2k$ for all events, with
the maximum over $B$ \emph{inside} the expectation. For every $k\ge1$,
\begin{equation}\label{eq:common}
 \E_{X\sim\mu}\!\left[
   \max_{B\subseteq\Omega}\left|
       \sum_{\omega\in B}p_\omega(X)-\mathbf{1}_{\{\sigma(X)\in B\}}
   \right|\right]\le \frac{C^d M}{\sqrt k}.
\end{equation}
In fact, one low-degree sum of squares bounds the error at every input.
Let $\Sigma_k$ be the cone of sums of squares of polynomials of degree
at most $k$. We identify polynomials on the cube modulo $x_i^2=1$.

\begin{theorem}[Simultaneous sum-of-squares certificate]\label{thm:main}
For $P_1,\ldots,P_M$ as above, any integer $k\ge1$ and any designated
sign pattern $\omega_0\in\Omega$, there are polynomials $p_\omega$
of degree at most $2k$ and a common $W\in\Sigma_k$ such that
$\sum_\omega p_\omega=1$ and every $p_\omega$ with $\omega\ne\omega_0$
is a square of a polynomial of degree at most $k$. At every $x$,
\[
 \sum_{\omega\in\Omega}
 |p_\omega(x)-\mathbf{1}_{\{\sigma(x)=\omega\}}|\le W(x),
 \qquad \mu(W)\le\min\left\{2,\frac{C^d M}{\sqrt k}\right\}.
\]
For every $f\colon\Omega\to[0,1]$, the polynomial
$p_f=\sum_\omega f(\omega)p_\omega$ satisfies
\[
 p_f-W/2\le f(\sigma)\le p_f+W/2,\qquad
 p_f+W/2,\ \ 1-p_f+W/2\in\Sigma_k .
\]
Consequently $\lambda(f(\sigma))\le\mu(f(\sigma))+\mu(W)$ for every
positive measure $\lambda$ with $\lambda(q^2)\le\mu(q^2)$ for all
$\deg q\le k$.
\end{theorem}

Since the coordinate errors sum to zero, the maximum in
\eqref{eq:common} is half their $\ell_1$ norm. For $K\ge2$ take
$k=\lfloor K/2\rfloor$.
A $K$-wise uniform law agrees with $\mu$ on the two sandwiching
polynomials for each event, proving the upper bound in
Theorem~\ref{thm:tv}. Section~\ref{sec:certificates} illustrates
the one-sided comparison for measures of mass less than one.

\Needspace{5\baselineskip}
\begin{corollary}[Optimality of a common certificate]\label{cor:certificate-lower}
For all positive integers $d,M,k$ there exist polynomials $P_1,\ldots,P_M$
for which every normalized degree-$2k$ vector with the pointwise error
bound in Theorem~\ref{thm:main} satisfies
$\mu(W)\ge c\min\{1,dM/\sqrt k\}$, even if $W$ is any polynomial of
degree at most $2k$.
\end{corollary}

Applying Theorem~\ref{thm:tv} to the $\binom m2$ pairwise differences
of $m$ degree-$d$ polynomials bounds the change in their entire ranking,
including ties, by $C^d\binom m2/\sqrt K$ in total variation.
The same bound holds for a winner chosen from the ranking with
independent randomness, and under degree-$K$ Gaussian moment matching
by Theorem~\ref{thm:gaussian-moments}.

In Section~\ref{sec:gaussian}, Theorem~\ref{thm:gaussian-certificate}
transfers the pointwise certificate to Euclidean sums of squares. This
yields the $C^d M/\sqrt K$ total-variation bound for the joint sign law
of $M$ degree-$d$ polynomials under degree-$K$ Gaussian moment matching
(Theorem~\ref{thm:gaussian-moments}) and an approximate variant
(Corollary~\ref{cor:gaussian-robust}). Conversely,
Proposition~\ref{prop:gaussian-lower} gives a total-variation lower
bound of order $\min\{1, dM/\sqrt K\}$ for the joint law of $M$
degree-$d$ signs under a $K$-wise standard Gaussian law in
dimension $2K$ with density bounded above and below by positive
absolute constants.

\subsection{Proof overview}

Two obstacles arise on the cube. First, imposing even parity on $t$
disjoint blocks of $K+1$ bits gives a $K$-wise uniform law supported on
a set of uniform measure $2^{-t}$, so an average error bound under
$\mu$ gives little control under $\nu$.

Second, for affine polynomials the value vector is a constant plus a
sum of independent bit contributions~\cite{CX}. Treating monomials as
independent fails already for $x_1x_2,x_2x_3,x_1x_3$, whose product is
one. We construct a pointwise certificate directly in the original bits.

\paragraph{Step 1. Select coordinates before observing the input.}
Let $Q$ be a nonvanishing multilinear polynomial of degree at most $D$.
Theorem~\ref{lem:list} gives a set $S_B$ of at most $B$ coordinates,
fixed for each $B\ge1$, such that outside a single set of uniform
measure at most $C^D/\sqrt B$,
\[
 \sum_{\substack{|I|=j\\I\cap S_B=\varnothing}}
       |D_I Q(x)|^2\le \frac{(4B)^j}{j!}|Q(x)|^2
       \qquad(1\le j\le D).
\]
Here $D_I$ differentiates once in each variable of $I$.
Applying the $O(D\sqrt n)$ average sensitivity bound of Section~\ref{sec:selection} to
disjoint groups of bits limits how often many groups can each change
the sign. We use this fact to choose $S_B$ simultaneously for all
derivative orders (Section~\ref{sec:selection}). The choice must be
independent of $x$ so that we can translate Walsh frequencies by
subsets of $S_B$ in Section~\ref{sec:kernels}.

To distinguish zero from either sign, we use both $P_i-t_i$ and
$P_i+t_i$ for a sufficiently small $t_i>0$. We apply the structural
theorem to the multilinear representative of the square of each shifted
polynomial. Section~\ref{sec:flip} converts its derivative bounds into
moment estimates for random flips outside $S_B$.

\paragraph{Step 2. Bound the Walsh kernel across a threshold.}
Write $e(x)$ for the coordinate vector indexed by $\sigma(x)$. We
apply a smooth Walsh cutoff $A$ to $e$ and square the coordinates.
Mass may pass to incorrect sign patterns, and the squares may fail
to sum to one. The ordinary kernel of $A$ controls the first error.
To bound the second error by a sum of squares, we test against
linear functionals $\Lambda$ on degree-$2k$ polynomials satisfying
$0\le\Lambda(q^2)\le\mu(q^2)$ for all $\deg q\le k$. Each such
$\Lambda$ inserts a positive contraction $T$ between two copies of
the cutoff, and the resulting signed kernel $K_T$ requires a
bilinear estimate. Proposition~\ref{prop:kernel} gives both
estimates for vector inputs, independently of their dimension, by
decomposing the cube across dyadic scales of $B$. For $K_T$,
geometric interpolation between one-endpoint and two-endpoint bounds
makes the sum over pairs of scales converge without a logarithmic
loss.

\paragraph{Step 3. Count each disagreement once.}
A union bound over the $2M$ shifted signs would discard cancellations
in $K_T$. We partition distinct patterns by their first differing bit.
Agreement of the preceding bits is the inner product of the two
standard basis vectors indexed by the prefixes. Hence one application
of the bilinear estimate per bit suffices, regardless of the number
of prefixes. Two applications of semidefinite duality
(Section~\ref{sec:certificates}) give a common sum of squares for
both errors. Adjusting one coordinate restores exact normalization.

Throughout, $c,C$ are positive absolute constants that may change
from line to line, and $\lesssim$ suppresses an absolute factor.

\section{Related work}\label{sec:related}

\paragraph{From halfspaces to polynomial thresholds.}
The $O(\varepsilon^{-2}\log^2(1/\varepsilon))$ bound of Diakonikolas,
Gopalan, Jaiswal, Servedio and Viola~\cite{DGJSV} for a single
halfspace prompted the question
of how the independence order depends on the degree.
Ben-Eliezer, Lovett and Yadin~\cite[Theorem~1]{BELY} treated
polynomials in a few normalized linear forms, with dependence on
the coefficient weight of the outer polynomial.
Diakonikolas, Kane and Nelson~\cite[Theorem~1.1 and Appendix~F]{DKN}
proved a dimension-free $\widetilde O(\varepsilon^{-9})$ bound for a
single quadratic (with $\widetilde O$ suppressing powers of
$\log(1/\varepsilon)$) and extended the argument to intersections of
a fixed number of quadratic thresholds.
An online manuscript by Kolin~\cite[Theorems~3 and~4]{Huang} reports
single-quadratic bounds of $\widetilde O(\varepsilon^{-4})$ in general
and $\widetilde O(\varepsilon^{-2})$ under a small-influence hypothesis.

For arbitrary $d$, Kane~\cite[Section~9]{Kane} outlined the extension
of his Gaussian argument to Bernoulli inputs and later listed
$O_d(\varepsilon^{-2^{O(d)}})$ as sufficient for both
laws~\cite[Table~1]{KaneTable}. Barak et al.~\cite[Section~5.3]{BGHMRS}
formulated the bounded-independence and interval invariance conjectures
in their study of codes. Kane and Meka~\cite[Theorem~A.1]{KM} proved
an interval comparison for the uniform distribution on a Reed--Muller
code. Theorem~\ref{cor:interval} applies to every $K$-wise uniform law.

Another line of work~\cite{BELY,DKN} uses regularity reductions to
decompose a single polynomial threshold into structured components
before applying bounded-independence estimates. Here we obtain
quantitative dimension-free bounds for arbitrary degree directly on
the cube, without a regularity reduction.

\paragraph{The joint sign law.}
Gopalan, O'Donnell, Wu and Zuckerman~\cite[Theorem~1.5]{GOWZ}
bounded the independence needed to fool decision trees of halfspaces.
Their bound depends on the depth and size of the tree and, for
discrete product laws, on the smallest positive atom of a coordinate.
They also treat Gaussian coordinates and uniform laws on intervals.
Cao and Xiao~\cite[Theorem~1.1]{CX} proved an $O(M/\sqrt K)$ total
variation bound for the joint ternary signs of $b+\sum_i X_i$
($X_i\in\R^M$) under $K$-wise independent rows versus the product of
their marginals, allowing arbitrary dependence within each row. Taking
$X_i$ to be a fixed vector times the $i$th bit recovers the affine case
of Theorem~\ref{thm:tv}, including ties. That framework applies to
additive or independent-block structures, whereas general degree-$d$
polynomials exhibit arbitrary monomial overlaps.

Short-seed pseudorandom generators have been constructed by Meka and
Zuckerman~\cite{MZ} for a single Boolean PTF, by Qin, Yao, Zhao and
Zhou~\cite{QYZZ} for thresholds of halfspaces, and by Yao and
Zhao~\cite{YZ} for functions of Gaussian PTFs.

In the Gaussian setting, Kane~\cite[Section~1.1]{KaneTable} noted the
order of the single-threshold independence lower bound, and Slot,
Tiegel and Wiedmer~\cite[Proposition~12]{STW} treated approximate
moments for one threshold. For laws matching Gaussian moments through
degree $K$, a preprint of Shmalo~\cite[Corollary~2.3]{Shmalo} reports
an approximation of continuity events by $K$-wise independent Gaussian
laws via orthogonal projections. In Section~\ref{sec:gaussian},
Theorem~\ref{thm:gaussian-certificate} establishes a self-contained
Euclidean sum-of-squares certificate that handles both exact Gaussian
moment matching (Theorem~\ref{thm:gaussian-moments}) and approximate
moments (Corollary~\ref{cor:gaussian-robust}) in a single framework.

\paragraph{Sensitivity and simultaneous derivative bounds.}
Gotsman and Linial~\cite{GL} studied the extremal average sensitivity
of polynomial thresholds. Harsha, Klivans and Meka~\cite{HKM} and
Diakonikolas, Raghavendra, Servedio and Tan~\cite{DRST} obtained
sublinear bounds for every fixed degree. Kane~\cite{KaneGL}
reached $\sqrt n$ up to powers of $\log n$ for fixed degree.

Several approaches simplify a polynomial threshold by fixing
coordinates. Diakonikolas, Servedio, Tan and Wan~\cite[Theorem~1]{DSTW}
give a decision tree in which a random path typically reaches a
function close to a regular polynomial threshold.
Kabanets, Kane and Lu~\cite{KKL} bound the probability that a random
restriction leaves a threshold far from constant. For regular
polynomials, Kane~\cite[Section~4.1]{KaneGL} compares the size of a
polynomial to that of a random directional derivative. Our
Lemma~\ref{sel:tail} bounds a sum of truncated squared derivative
ratios without a regularity hypothesis. Theorem~\ref{lem:list} then
selects a set of coordinates before the input is drawn. Outside a
single exceptional event, it bounds all derivatives in the remaining
coordinates relative to the value of the polynomial.

\paragraph{Sandwiching and sums of squares.}
Bazzi's duality~\cite{Bazzi,DGJSV} relates bounded independence to
pointwise polynomial bounds for a given Boolean function. Gopalan et
al.~\cite[Theorem~4.1]{GMRTV} composed sandwiching approximations on
disjoint inputs while controlling Fourier $\ell_1$ norms, and Klivans,
Stavropoulos and Vasilyan~\cite[Theorem~23]{KSV} gave sandwiching
degree bounds for functions of halfspaces. For finite row alphabets,
Cao and Xiao~\cite[Corollary~7.1]{CX} obtained row-degree-$r$
sandwiches for each event of the additive signs with sharp mean gap
$O(\min\{1,M/\sqrt r\})$. Theorem~\ref{thm:main} makes the
approximation simultaneous over all events, with a common
sum-of-squares error bound and sum-of-squares upper polynomials, giving
the one-sided comparison \eqref{cert:transfer}.

\section{A fixed set of coordinates for all derivative orders}\label{sec:selection}

Fix an integer $D\ge1$ and a real multilinear polynomial $Q$ of
degree at most $D$ that never vanishes on $\{-1,1\}^n$. We use the
multilinear representative of each function on the cube. Write $X\sim\mu$ for a
uniform point and $x^Z$ for the point obtained by reversing the signs
in $Z$. For $U\subseteq[n]$, collect the mixed derivatives of order $j$
on distinct coordinates of $U$ into the vector
\[
 R_{j,U}(x)=(D_IQ(x))_{I\subseteq U,\ |I|=j},
 \qquad D_I=\prod_{i\in I}\partial_i .
\]
For each $B\ge1$ we seek a single set of at most $B$ coordinates
whose removal controls all $D$ derivative norms relative to $|Q(X)|$,
except with probability at most $C^D/\sqrt B$ (Theorem~\ref{lem:list}).
Bounds on disjoint groups of derivatives give such a set by packing,
but the set can depend on $X$. To choose it before sampling $X$,
we compare conditional moments of two independent completions of a
random restriction. The dependence on the mass of the conditioning
set permits summation over scales without a logarithmic loss.

\subsection{Changes on disjoint sets}

We use the total influence bound of \cite[Theorem~1]{AS}.
For a binary polynomial threshold $f$ of degree at most $D$ on $n$ bits,
\[
 \sum_{i=1}^n\Pr\{f(X)\ne f(X^{\{i\}})\}\le 8D\sqrt n .
\]
For $D>n$ the trivial bound $n$ suffices. A constant perturbation
on the finite cube implements either binary convention at zero.
If $Z$ is formed by including each coordinate of a fixed set
independently with probability $0\le p\le1/2$, independently of $X$, then
\begin{equation}\label{sel:noise}
 \Pr\{f(X)\ne f(X^Z)\}\lesssim D\sqrt p .
\end{equation}
Indeed, for $p>0$ assign each eligible coordinate independently and
uniformly to one of $m=\lfloor1/p\rfloor$ groups. Multiply the initial
uniform signs in each group by one independent fair sign. As a function
of the $m$ new signs the threshold still has degree at most $D$.
Reversing one uniformly chosen group sign costs at most $8D/\sqrt m$
by total influence. The point before the reversal is uniform independently
of the groups, so this gives the bound at flip rate $1/m$.
For rates up to $1/2$ the change probability is nondecreasing by Walsh
expansion, since the multiplier at a set meeting the eligible coordinates
in $s$ positions is $(1-2p)^s$. At $p=0$ there is no change.

Two elementary estimates will be useful. For a polynomial $V(w)=
\sum_{a=0}^N v_a w^a$ with values in a Hilbert space and $N\ge1$, put
$w_i=1/4+i/(4N)$ for $0\le i\le N$. Then
\begin{equation}\label{sel:interpolation}
 \sum_{a=0}^N\|v_a\|\le C^N\max_{0\le i\le N}\|V(w_i)\|.
\end{equation}
Indeed, the numerator of the $i$th Lagrange basis polynomial has
coefficient absolute sum at most $(3/2)^N$, and its denominator has
magnitude $(4N)^{-N}i!(N-i)!$. Summing over $i$ gives a bound of
$(12N)^N/N!\le(12e)^N$.

We also use the uniform hypercontractive inequality \cite[Chapter~9]{OD},
\begin{equation}\label{sel:hyper}
 \|V\|_{q,\mu}\le(q-1)^{a/2}\|V\|_{2,\mu}
 \qquad(q\ge2,\ \deg V\le a),
\end{equation}
where $\|V\|_{q,\nu}=\nu(|V|^q)^{1/q}$ and $\nu(g)$ denotes integration
against $\nu$. For a product of signs with both atom masses at least
$1/4$ on each coordinate, the bound at $q=4$ holds with $4^a$ in
place of $3^{a/2}$. In fact, on one coordinate the map
$c+g\mapsto c+g/4$ for centered $g$ contracts $L^2$ to $L^4$.
Expanding the fourth power and using $\|g\|_\infty\le2\|g\|_2$ gives
$\E(c+g/4)^4\le(c^2+\E g^2)^2$. The tensor product contracts by
Minkowski's inequality, moving the outer $L^4$ norm inside an $L^2$
norm one variable at a time. Its inverse multiplies the coefficient of
each product of $j$ centered signs by $4^j$, proving the bound.

\begin{lemma}\label{sel:tail}
For every nowhere-zero multilinear $V$ of degree at most $D$ put
\[
 H_V(x)=\sum_i\min\left(1,\frac{|D_i V(x)|^2}{|V(x)|^2}\right),
 \qquad D_i=\partial_i .
\]
For $u>0$ we have $\mu\{H_V\ge u\}\le C^D/\sqrt u$.
\end{lemma}

\begin{proof}
Fix a point $x$ and $b$ disjoint blocks of coordinates $U_1,\ldots,U_b$.
Independently for each block freeze it with probability $1/2$,
an event denoted by $F_i$ for block $i$. Otherwise choose a rate
$\theta_i=1/4+J_i/(4D)$, where $J_i$ is binomial with parameters
$D,1/2$, and flip the bits of that block independently at this rate.
Set $\theta_i=0$ on $F_i$. Write $Y$ for the resulting point,
leaving the other coordinates unchanged, and $\nabla_i V$ for the
gradient in block $i$. With $L=\E V(Y)^2$ we claim
\begin{equation}\label{sel:block}
 \E V(Y)^4\le C^D L^2,\qquad
 \sum_{i=1}^b\E\bigl[\mathbf{1}_{F_i}\|\nabla_i V(Y)\|^2\bigr]\le C^D L .
\end{equation}

Conditional on the rates, the preceding product estimate applies on the
unfrozen coordinates. The conditional second moment $G=\E[V(Y)^2\mid
(\theta_i)_i]$ is a polynomial of degree at most $4D$ in independent
fair bits. Indeed the reduced square has degree at most $2D$, and the
conditional mean of each sign has degree at most two in the bits for
its freeze decision and binomial count. As $G\ge0$,
$\|G\|_2\le\|G\|_1^{1/3}\|G\|_4^{2/3}$ and
\eqref{sel:hyper} give $\|G\|_2\le C^D\E G$. This proves the first bound.

For the second, fix the outcomes outside block $i$, and write $W$
for the resulting polynomial on this block.
At a positive rate $\theta$, projection onto the centered single signs gives
\[
 \Var_\theta W\ge4\theta(1-\theta)\|\E_\theta\nabla_i W\|^2 .
\]
Here and below the expectation at rate $\theta$ starts at the given
point $x$. The expected gradient is a polynomial in $\theta$ of
degree at most $D$, and at zero it is the gradient at the frozen
assignment. By \eqref{sel:interpolation}, the squared norm there is at
most $C^D$ times the largest of the displayed variances at the positive
nodes. Each node has probability at least $2^{-D-1}$.
By total variance the frozen squared norm is thus at most $C^D$
times the variance under the full block law.
Averaging and summing these conditional variances costs at most $DL$.
Indeed the orthogonal expansion in the independent blocks has terms
involving at most $D$ blocks, and the sum counts each squared
coefficient once per block it involves. This proves \eqref{sel:block}.

Suppose now that $\|\nabla_i V(x)\|\ge |V(x)|$ in every block.
By the first bound of \eqref{sel:block} and Paley--Zygmund,
$|V(Y)|^2\ge L/2$ with probability at least $A_0^{-D}$ for an
absolute $A_0$.
By the second bound and Markov's inequality, the sum of squared
gradients in the frozen blocks exceeds $C_1^D L$ with probability at
most $A_0^{-D}/4$ for a sufficiently large absolute $C_1$.
Choose $b=\lceil C_2^D\rceil$ so that $b>32C_1^D$ and the probability
of fewer than $b/4$ freezes is at most $A_0^{-D}/4$, by the binomial
tail bound. On the simultaneous good event some frozen block $i$
satisfies $\|\nabla_i V(Y)\|\le |V(Y)|/2$.
The angle between $(V,\nabla_i V)$ at $x$ and at $Y$ is therefore
at least $\pi/4-\arctan(1/2)$, by comparing their angles to the first
coordinate line. For each $i$ let $f_i$ be the sign of an independent
standard Gaussian linear form applied to $(V,\nabla_i V)$.
The chance of opposite signs on two nonzero vectors is their angle
divided by $\pi$, by rotational invariance. Hence
\begin{equation}\label{sel:angle}
 \sum_{i=1}^b\Pr\{F_i,\ f_i(x)\ne f_i(Y)\}\ge C^{-D}.
\end{equation}

To apply this estimate, assign each coordinate independently to
block $i$ with probability $a=8b/u$ for each $1\le i\le b$,
leaving it unassigned otherwise. We may assume $ba\le1/2$, since for
$u<16b^2$ the desired conclusion follows by increasing $C$.
If $H_V(x)\ge u$, the sum of its summands in each block has mean
at least $8b$ and variance at most its mean. Chebyshev's inequality
and a union bound give probability at least $1/2$ that every such
sum is at least one. This ensures the gradient assumption for
\eqref{sel:angle}.

To bound the left side of \eqref{sel:angle} on average, we include all
assignments, even those that fail the gradient test. Draw the rates
independently of the assignment, including for empty blocks.
Conditioning on $U_i$, its freeze, the Gaussian coefficients defining
$f_i$ and all other rates fixes $f_i$ and leaves $X$ uniform.
Off $U_i$ the assignments are independent, with probability $a/(1-a)$
for each block $j\ne i$.
The resulting flips are independent of $X$ and of one another,
with common rate $a\sum_{j\ne i}\theta_j/(1-a)\le ba$.
By \eqref{sel:noise} the change probability is at most $CD\sqrt{ba}$.
Consequently $C^{-D}\mu\{H_V\ge u\}\le CDb\sqrt{ba}$, proving the
claim since $b\le C^D$.
\end{proof}

\begin{lemma}\label{lem:change}
For any fixed $W\subseteq[n]$, let $Z$ include each coordinate of $W$
independently with probability $0\le p\le1/2$, independently of $X$,
and include no other coordinates. Then
\begin{equation}\label{sel:change}
 \Pr\{|Q(X^Z)|>2|Q(X)|\}\le C^D\sqrt p .
\end{equation}
For disjoint fixed sets $U_1,\ldots,U_m$ and $1\le j\le D$,
\begin{equation}\label{sel:groups}
 \sum_{i=1}^m \mu\{\|R_{j,U_i}\|>|Q|\}\le C^D\sqrt m .
\end{equation}
\end{lemma}

\begin{proof}
For fixed disjoint sets $T_1,\ldots,T_m$ use $m$ independent fair
signs to toggle the signs on these sets at a uniform starting point.
With the starting point fixed, the resulting value of $Q$ is a
nowhere-zero polynomial of degree at most $D$ in the new signs.
The absolute change under one toggle is twice the magnitude of the
corresponding derivative. Averaging over the starting point restores the
uniform law. Integrating Lemma~\ref{sel:tail} up to $m$ therefore gives
\begin{equation}\label{sel:toggle}
 \sum_{i=1}^m\E\min\left(1,
       \frac{|Q(X^{T_i})-Q(X)|^2}{|Q(X)|^2}\right)\le C^D\sqrt m .
\end{equation}
Indeed, denoting the polynomial in the new signs by $V$, the sum of
the truncated terms is at most $4H_V$ and $H_V\le m$.
For $p>0$ take $m=\lfloor1/p\rfloor$ and make one independent choice
per coordinate in $W$. Place it in $T_i$ with probability $p$ for each
$i$, or in no set with probability $1-mp$.
Each $T_i$ has the law of $Z$, and the event in \eqref{sel:change}
makes its summand one. Dividing \eqref{sel:toggle} by $m$ proves
\eqref{sel:change} for $p>0$, while $p=0$ gives equality.

For \eqref{sel:groups}, take $T_i$ to be a random subset of $U_i$
with the positive rate $1/4+J_i/(4D)$ used above, with no freezing.
Fix $x$ and one block $U=U_i$, and let $Y=x^{T_i}$.
At a given rate $\theta$, expansion about the means of the independent
signs in $U$ gives
\[
 \E_\theta|Q(Y)-Q(x)|^2\ge
 [4\theta(1-\theta)]^j\|\E_\theta R_{j,U}(Y)\|^2 .
\]
Indeed the coefficient of a product of $j$ centered signs is the
corresponding expected derivative. Interpolating this vector to
$\theta=0$ by \eqref{sel:interpolation} shows that if
$\|R_{j,U}(x)\|>|Q(x)|$, some node has second moment on the left
at least $C^{-D}|Q(x)|^2$. Its probability is at least $2^{-D}$.
At this node the fourth moment estimate for biased signs and
Paley--Zygmund show that the expected truncated ratio in
\eqref{sel:toggle} is at least $C^{-D}$, with a larger absolute
constant also accounting for the choice of node.
Average \eqref{sel:toggle} over the disjoint random sets to obtain
\eqref{sel:groups}.
\end{proof}

\subsection{A common weight under conditioning}

We will condition on sets where a derivative bound fails. The conditional
law $\nu$ may inflate the second moments of polynomials by a factor $A$
in addition to a factor exponential in their degree. The next lemma first
bounds the combined relative contribution \eqref{sel:array} of many
derivatives, each with its own exceptional set. Theorem~\ref{lem:list}
applies \eqref{sel:array} directly to control the derivatives outside a
fixed coordinate set $S$. The lemma then extracts a single weight $w$ in
\eqref{sel:common} that works for every low-degree polynomial and every
small set. Lemma~\ref{sel:raw} uses \eqref{sel:common} to weight the
$j$-sets before packing, since the packed groups and their exceptional
sets depend on those weights.

The exponent of $A$ matters here. In the proof of Theorem~\ref{lem:list},
conditioning on successively smaller sets makes $A$ grow like $2^i$.
An exceptional probability proportional to $A^{-1/2}$ lets us select
coordinates at a cost proportional to $2^{i/2}$ at a fixed scale.
This leaves geometric decay in the final sum. We obtain the square root
by comparing eighth moments before applying Cauchy--Schwarz on a small set.

\begin{lemma}\label{sel:weight}
Let $\nu$ be a probability on the cube such that for some $A\ge1$,
\begin{equation}\label{sel:comparison}
 \nu(f^2)\le A\,6^\ell\mu(f^2)
       \qquad(\deg f\le\ell,\ \ell=0,1,\ldots).
\end{equation}
Let $L=6\cdot7=42$, where $7$ comes from squaring the
hypercontractive bound at $q=8$. For each integer $m\ge0$ set
\[
 C_0=1+64L^2,\qquad \eta_m(A)=2^{-10} A^{-1/2} C_0^{-2m}.
\]
Suppose the polynomials $q_1,\ldots,q_N$ have degrees at most $m$ and
the sets $F_i$ satisfy $\nu(F_i)\le\eta_m(A)$. With the ratio defined
as zero where the denominator vanishes,
\begin{equation}\label{sel:array}
 \nu\left(\frac{\sum_i\mathbf{1}_{F_i}q_i^2}{\sum_i q_i^2}\right)\le 1/16 .
\end{equation}
There is a single weight $0\le w\le1$ with $\nu(w)\ge3/4$ such that
\begin{equation}\label{sel:common}
 \nu(\mathbf{1}_F w f^2)\le \tfrac12\nu(w f^2)
 \qquad\text{whenever }\nu(F)\le\eta_m(A),\quad \deg f\le m .
\end{equation}
\end{lemma}

\begin{proof}
For $\deg f\le\ell$, the multilinear representative of $f^4$ has
degree at most $4\ell$. Applying \eqref{sel:comparison} to $f^4$ and
taking fourth roots leaves only $A^{1/4}$. By \eqref{sel:hyper},
\[
 \|f\|_{4,\nu}^2\le\|f\|_{8,\nu}^2
       \le A^{1/4}6^\ell\|f\|_{8,\mu}^2
       \le A^{1/4}L^\ell\mu(f^2) .
\]
Write $\chi_I(x)=\prod_{i\in I}x_i$.
For $g$ supported on a set $F$ with $\nu(F)\le\zeta$ we obtain
\begin{equation}\label{sel:small}
 \sum_{|K|=\ell}|\nu(g\chi_K)|^2
       \le A^{1/4}\sqrt\zeta\,L^\ell\nu(g^2) .
\end{equation}
Indeed, pairing the vector of coefficients with a unit vector gives
$\nu(gf)$ for a Walsh polynomial $f$ with $\mu(f^2)=1$. Thus
\[
 |\nu(gf)|^2\le\nu(g^2)\nu(\mathbf{1}_F f^2)
       \le\nu(g^2)\sqrt\zeta\,\|f\|_{4,\nu}^2 .
\]
We will use \eqref{sel:small} for degrees that can far exceed $m$.

The next step removes any dependence on the number of polynomials.
Multiplying all $q_i$ by the same Walsh character preserves the ratio
in \eqref{sel:array}. We use all characters of order at most $s$ so
that the number of copies offsets the dimension of their span in a
trace estimate. We choose $s=\lfloor n/(64L^2)\rfloor$ so that the
relative multiplicity of a frequency difference of order $\ell$
offsets the factor $L^\ell$ in \eqref{sel:small} and leaves a
summable factor $2^{-\ell}$.

Write $d_b=\sum_{i=0}^b\binom ni$,
with the conventions $d_b=0$ for $b<0$ and $d_b=2^n$ for $b\ge n$.
Let $N_K$ count ordered pairs $I,I'$ of sizes at most $s$ with
$I\triangle I'=K$. For $\ell=|K|$ we have
\begin{equation}\label{sel:shifts}
 N_K\le d_s(2L)^{-\ell},\qquad d_{s+m}\le C_0^m d_s .
\end{equation}
In fact, $I$ and $I'$ have a common part outside $K$ of size at most
$s-\lceil\ell/2\rceil$. Thus $N_K\le2^\ell d_{s-\lceil\ell/2\rceil}$.
For $1\le b\le s$ compare consecutive binomial coefficients to get
$d_{b-1}/d_b\le b/(n-b+1)\le2s/n$. Since
$2\sqrt{2s/n}\le1/(2L)$, this proves the first inequality for $s>0$.
For $s=0$ only $K=\varnothing$ occurs. The second follows from
$d_{b+1}\le(1+n/(b+1))d_b$ for $b\ge s$.

Put $u_i=q_i/(\sum_j q_j^2)^{1/2}$, using zero at common zeros,
and $v_i=\mathbf{1}_{F_i}u_i$. The quantity to bound in
\eqref{sel:array} is $a=\nu(\sum_i v_i^2)$.
Form maps $U,V$ from the Euclidean space on pairs $(i,I)$,
$|I|\le s$, into $L^2(\nu)$, with columns $u_i\chi_I$ and
$v_i\chi_I$, respectively.
The columns of $U$ belong to one space of dimension at most $d_{s+m}$,
obtained by multiplying all polynomials of degree at most $s+m$ by
the same reciprocal denominator. Since $\chi_I^2=1$ and $u_i v_i=v_i^2$,
the trace counts $d_s$ copies of $a$. Thus
\begin{equation}\label{sel:trace}
 d_s^2 a^2=|\tr(U^*V)|^2
       \le d_{s+m}\|U^*V\|_{\mathrm{HS}}^2 .
\end{equation}
This is Cauchy--Schwarz against the projection onto the range of
$U^*V$, with $\mathrm{HS}$ denoting the Hilbert--Schmidt norm.
Apply \eqref{sel:small} to $g=u_i v_j$, supported on $F_j$, and use
\eqref{sel:shifts}. If all $\nu(F_j)\le\zeta$, then
\begin{align*}
 \|U^*V\|_{\mathrm{HS}}^2
 &=\sum_{i,j}\sum_{K\subseteq[n]}N_K|\nu(u_i v_j\chi_K)|^2\\
 &\le d_s A^{1/4}\sqrt\zeta\,
    \sum_{\ell=0}^n 2^{-\ell}
          \nu\left(\left(\sum_i u_i^2\right)\left(\sum_j v_j^2\right)\right)
 \le 2d_s A^{1/4}\sqrt\zeta\,a .
\end{align*}
Here $\sum_i u_i^2\le1$. Inserting this estimate in \eqref{sel:trace}
leaves only the ratio $d_{s+m}/d_s$ of dimensions, so
\[
 a\le 2C_0^m A^{1/4}\sqrt\zeta
     =1/16\qquad\text{when }\zeta=\eta_m(A).
\]

To get the same weight in \eqref{sel:common} for all pairs $(F,f)$,
consider the compact convex set of weights in $[0,1]$ with $\nu(w)\ge3/4$.
If the closed inequalities in \eqref{sel:common} have no common solution,
compactness gives a finite subfamily with this property.
The vector of left sides minus right sides as the weight varies then
ranges over a compact convex set disjoint from the closed negative
orthant. Strict separation gives a nonnegative linear combination of
the differences that is positive for every admissible weight.
Absorbing square roots of the coefficients into the polynomials gives
\[
 \nu\left(w\sum_i(\mathbf{1}_{F_i}-1/2)q_i^2\right)>0
 \qquad\text{for all such }w .
\]
Let $H$ be the set where the sum multiplying $w$ is positive.
If $\nu(H)\le1/4$, then $w=\mathbf{1}_{H^c}$ is admissible and makes
the integral nonpositive. Thus $\nu(H)>1/4$, and the ratio in
\eqref{sel:array} exceeds $1/2$ throughout $H$. Its expectation
exceeds $1/8$, contradicting \eqref{sel:array}.
\end{proof}

\subsection{Packing weighted sets}

After averaging squared derivatives with the common weight, we will
assign a nonnegative weight to each $j$-set of coordinates. A large
weight inside a group will imply a lower bound on the probability of
the event in \eqref{sel:groups}. The next lemma shows how to find
many disjoint such groups whenever a small deletion cannot reduce
the total weight sufficiently.

\begin{lemma}\label{sel:packing}
Give the $j$-subsets of $[n]$ nonnegative weights, where $j\ge1$.
The weight inside $U$ is the sum over $j$-subsets of $U$.
For every integer $m\ge1$, at least one of the following holds.
\begin{enumerate}
 \item There are at least $m/3$ pairwise disjoint sets, each with
       inside weight at least three.
 \item Deleting at most $\binom{j+1}{2}(m-1)$ vertices leaves
       inside weight less than $3(8jm)^j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Work with the undeleted vertices and write $W(A)$ for the sum of the
remaining weights on sets containing $A$.
At level $l=j,j-1,\ldots,1$, call an $l$-set heavy when
$W(A)\ge3(8jm)^{j-l}$. If there are $m$ disjoint heavy $l$-sets,
keep these as cores and stop. Otherwise delete the union of a
maximal disjoint family of heavy $l$-sets, at a cost of at most
$l(m-1)$ vertices. By maximality, every surviving $l$-set lies
below the threshold, and later deletions only decrease its weight.
If the process reaches level zero, we have deleted at most
$\sum_{l=1}^j l(m-1)=\binom{j+1}{2}(m-1)$ vertices. The second
conclusion then holds unless the remaining weight is at least
$3(8jm)^j$, in which case we take $m$ empty cores.

If the stopping level is $j$ the cores themselves suffice. Otherwise
let $q=j-l\ge1$. For each core discard its extensions meeting any
other core. Each other core vertex costs at most $3(8jm)^{q-1}$ by
the bound at level $l+1$. Thus the weight $V$ of the remaining
extensions of each core is at least $(7/8)3(8jm)^q$.
Color each remaining noncore vertex independently and uniformly with
one of $m$ colors, one color per core. Add to each core all vertices
of its color, giving disjoint sets.

For a fixed core, let $w_F$ be the weight of its extension by a
$q$-set $F$. Let $Z$ be the sum of $w_F$ over those $F$ whose
vertices all receive the core's color. Then $\E Z=V/m^q\ge21$.
Two remainders $F,G$ both qualify with probability
$m^{-2q}m^{|F\cap G|}$. Expand the last factor as
$\sum_{T\subseteq F\cap G}(m-1)^{|T|}$.
For nonempty $T\subseteq F$, the sum of $w_G$ over $G\supseteq T$
is at most $3(8jm)^{q-|T|}$ by the larger-set bounds.
Consequently
\[
 \frac{\E Z^2}{(\E Z)^2}
 \le 1+\frac87\sum_{h=1}^q\binom qh(8j)^{-h}
 \le 1+\frac87(e^{1/8}-1)<2 .
\]
Paley--Zygmund gives $\Pr\{Z\ge3\}\ge (6/7)^2/2>1/3$.
By linearity of expectation, some coloring gives at least $m/3$
disjoint sets with inside weight at least three.
\end{proof}

\subsection{Pointwise deletion and the law on the failure set}

For $1\le j\le D$ and a real number $b>0$, define
\[
 E_{j,b}=
 \{x:\ \|R_{j,[n]\setminus S}(x)\|^2>b^j|Q(x)|^2
          \text{ for every }S\subseteq[n]\text{ with }|S|\le b\}.
\]
Thus $E_{j,b}$ records failure even when we can choose $S$ after
seeing $x$. Taking $f=1$ in the next lemma bounds its probability.
The estimate for general $f$ will also control the distribution of
the derivatives on subsets of $E_{j,b}$.

\begin{lemma}\label{sel:raw}
For every $\ell\ge0$ and polynomial $f$ of degree at most $\ell$,
\begin{equation}\label{sel:raw-estimate}
 \mu(\mathbf{1}_{E_{j,b}}f^2)\le \frac{C^D}{\sqrt b}\,6^\ell\mu(f^2) .
\end{equation}
\end{lemma}

\begin{proof}
Fix $j,D$ and a dimension bound $N$. For the moment we use the
unknown quantity
\[
 R=\sup_{n\le N,\,Q,\,b>0}\sqrt b\,\mu(E_{j,b}),
\]
where $Q$ ranges over the nowhere-zero polynomials of degree at most
$D$ on each cube. We know only that $R\le\sqrt N$, since deleting all
coordinates makes $E_{j,b}$ empty for $b\ge n$. Every restriction of
$Q$ belongs to the same class, so the definition of $R$ also bounds
the failure probability on each restricted cube. Taking two independent
completions gives a second moment estimate in terms of $R$. For a
near maximizer, conditioning on failure cancels the factor $R$ in
that estimate. We can then apply the packing lemma to bound $R$
independently of $N$.

Fix an example and abbreviate $E=E_{j,b}$ and $\rho=\mu(E)$.
At any $x\in E$, let $w_I=|D_IQ(x)/Q(x)|^2$ for $|I|=j$.
We first truncate these weights so that no single coordinate carries
too much of their sum. More precisely, we can choose $0\le a_I\le w_I$
such that
\[
 \sum_I a_I=b^j,\qquad
 \sum_{I\ni i}a_I\le j b^{j-1}\quad(i\in[n]).
\]
To see this, maximize the total subject to the vertex bounds, the
individual bounds and the cap $b^j$ on the total. If the maximum
were smaller than $b^j$, fewer than $b$ vertices would be saturated,
since the sum of vertex loads is $j$ times the total. Every $I$
avoiding the saturated vertices would have $a_I=w_I$, as otherwise
we could increase $a_I$. Deleting the saturated vertices would then
leave original weight less than $b^j$, contradicting $x\in E$.

Choose a random set $W$ with independent inclusion probability $1/2$.
The total $\sum_{I\subseteq W}a_I$ has mean $2^{-j}b^j$ and
variance at most
\[
 \sum_i\left(\sum_{I\ni i}a_I\right)^2\le j^2 b^{2j-1},
\]
since disjoint sets have independent inclusion events.
By Chebyshev's inequality, the total is at least $2^{-j-1}b^j$
except with probability at most $C^D/b$. Put $c=2^{-j-4}/j$.
Deleting at most $cb$ vertices costs at most $cjb^j$, leaving
weight at least $(2^{-j-1}-cj)b^j>(cb)^j$ on this event.
Fixing the coordinates outside $W$ to their values at $x$ preserves
all derivatives within $W$ at this point. Since $a_I\le w_I$, the
restricted polynomial therefore fails at $x|_W$ at scale $cb$.

Now choose $W$ first, draw uniform signs outside $W$, and take
independent uniform completions $X,Y$ on $W$. Each of $X,Y$ is
individually independent of $W$. By the preceding argument and the
definition of $R$ in the restricted dimension,
\begin{equation}\label{sel:two}
 \Pr\{X,Y\in E\}\le\frac{R^2}{cb}+\frac{2C^D\rho}{b}.
\end{equation}
To see this, condition on $W$ and the common outside signs
$z=X_{W^c}=Y_{W^c}$. Let $A_X,A_Y$ denote failure at scale $cb$
for $Q(\,\cdot\,,z)$ at the respective completions. These events
are then independent and have probability at most $R/\sqrt{cb}$
each. Both are empty if $W$ is empty. On the other hand, given
$X=x$, the set $W$ still has its original product law. Thus
$\Pr\{X\in E,A_X^c\}\le C^D\rho/b$, and likewise for $Y$.
Together with $\Pr(A_X\cap A_Y)$ these two bounds give
\eqref{sel:two}.
The pairs $(X_i,Y_i)$ are independent across $i$ and have correlation
$1/2$, since outside $W$ the two signs agree and inside $W$ they
are independent. Writing $\widehat g(I)=\mu(g\chi_I)$, we obtain by
weighted Cauchy--Schwarz
\begin{align}
 \mu(\mathbf{1}_E f^2)
 &\le
 \left(\sum_I2^{-|I|}\widehat{\mathbf{1}_E}(I)^2\right)^{1/2}
 \left(\sum_I2^{|I|}\widehat{f^2}(I)^2\right)^{1/2}\notag\\
 &\le \Pr\{X,Y\in E\}^{1/2}\,6^\ell\mu(f^2) .\label{sel:moment}
\end{align}
The first factor is the square root of the joint probability by
Walsh expansion. Since the reduced square has degree at most $2\ell$,
the second factor is at most $2^\ell\|f\|_{4,\mu}^2$, which is at
most $6^\ell\mu(f^2)$ by \eqref{sel:hyper}.

To prove $R\le C^D$ we may assume $R\ge1$. Choose an example with
$\sqrt b\,\rho\ge R/2$, so $b\ge R^2/4$. In \eqref{sel:two}, both
terms can now be bounded in terms of $\rho$ alone, since
\[
 \frac{R^2}{cb}\le \frac{4\rho^2}{c},
 \qquad \frac{\rho}{b}\le\frac{4\rho^3}{R^2}\le4\rho^2 .
\]
As $c^{-1}\le C^D$, this gives $\Pr\{X,Y\in E\}\le C^D\rho^2$.
Dividing \eqref{sel:moment} by $\rho$ shows that
$\nu=\mu(\,\cdot\mid E)$ satisfies \eqref{sel:comparison} with
$A\le C^D$, uniformly in $N$.

Apply Lemma~\ref{sel:weight} with $m=D-1$ to get a common weight
$w$ and put $\eta=\eta_{D-1}(A)\ge C^{-D}$. We use the same $w$
to assign a weight to every $j$-set, before choosing any groups of
coordinates. Define
\[
 v_I=\frac{\nu(w|D_IQ|^2)}{\nu(w|Q|^2)} .
\]
This normalization is well defined because $\nu(w)\ge3/4$ and $Q$
never vanishes. For $U\subseteq[n]$ let $F_U=\{\|R_{j,U}\|>|Q|\}$.
If $\nu(F_U)\le\eta$, we can apply \eqref{sel:common} to each
$D_IQ$ with $I\subseteq U$ and $|I|=j$, since its degree is at most
$D-1$. Summing and using the definition of $F_U$ gives
\[
 \tfrac12\nu(w\|R_{j,U}\|^2)
 \le \nu(\mathbf{1}_{F_U^c}w\|R_{j,U}\|^2)
 \le \nu(w|Q|^2).
\]
Consequently, any group with inside weight at least three has
$\nu(F_U)>\eta$ and hence $\mu(F_U)\ge\rho\eta$. For $a$ disjoint
such groups, \eqref{sel:groups} gives
\[
 a\eta\rho\le C^D\sqrt a,\qquad
 a\le \frac{C_1^D b}{R^2}.
\]

Suppose $R>C_2^D$ for a sufficiently large absolute $C_2$. Since
$b\ge R^2/4$ and $j\le D$, we can choose $C_2$ so that
\[
 m=\left\lfloor\frac{b}{100(j+1)^2}\right\rfloor
       \ge \frac{b}{200(j+1)^2},
 \qquad \frac{C_1^D b}{R^2}<\frac{m}{3}.
\]
The bound on $a$ rules out the first alternative of
Lemma~\ref{sel:packing}. The second gives a set $S$ of at most
$\binom{j+1}{2}(m-1)\le b$ vertices whose deletion leaves total
weight less than $3(8jm)^j\le b^j$. Yet for this fixed $S$,
integrating the defining inequality on $E$ against $w\,d\nu$ gives
\[
 \sum_{\substack{|I|=j\\I\cap S=\varnothing}} v_I
   =\frac{\nu(w\|R_{j,[n]\setminus S}\|^2)}{\nu(w|Q|^2)}> b^j .
\]
This contradiction proves $R\le C_2^D$ uniformly in $N$.
For an arbitrary example \eqref{sel:two} now gives
$\Pr\{X,Y\in E\}\le C^D/b$, and \eqref{sel:moment} proves
\eqref{sel:raw-estimate}.
\end{proof}

\subsection{From pointwise choices to a fixed coordinate set}

At each scale we select coordinates that occur frequently among the
pointwise choices. Lemma~\ref{sel:weight} shows that deleting them
controls all derivative orders on at least half of the points under
consideration. We repeat on the remaining points and use the decay
in mass to combine the choices over all scales.

\smallskip
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Simultaneous derivative bounds outside a fixed coordinate set]\label{lem:list}
Let $Q$ be a real multilinear polynomial of degree at most $D\ge1$
that never vanishes on $\{-1,1\}^n$, and let $\mu$ be uniform on this
cube. For each real $B\ge1$ there exist a fixed set $S_B\subseteq[n]$
of at most $B$ coordinates and a set $H\subseteq\{-1,1\}^n$ with
$\mu(H^c)\le C^D/\sqrt B$, for an absolute constant $C$, such that
every $x\in H$ satisfies
\begin{equation}\label{sel:list}
 \sum_{\substack{|I|=j\\ I\cap S_B=\varnothing}}|D_I Q(x)|^2
 \le \frac{(4B)^j}{j!}|Q(x)|^2
 \qquad(1\le j\le D).
\end{equation}
\end{theorem}
\end{minipage}\par

\begin{proof}
For $b=1,2,4,\ldots$ let $X_b$ consist of points where $b$ is the
first scale with $x\notin\bigcup_{j=1}^D E_{j,b}$.
These sets partition the cube because every point qualifies by the
time $b\ge n$. For $b>1$, each $x\in X_b$ belongs to some $E_{j,b/2}$.
Summing Lemma~\ref{sel:raw} over the $D$ orders gives, with a constant
$1\le K_D\le C^D$ also covering $b=1$,
\begin{equation}\label{sel:layer}
 \mu(\mathbf{1}_{X_b}f^2)\le K_D b^{-1/2}6^\ell\mu(f^2)
 \qquad(\deg f\le\ell).
\end{equation}
For each $x\in X_b$ and each $j$, choose a set of at most $b$ coordinates
witnessing $x\notin E_{j,b}$. Their union $S_x$ over $j$ satisfies
$|S_x|\le Db$ and
$\|R_{j,[n]\setminus S_x}(x)\|^2\le b^j|Q(x)|^2$ for every $j$.

Consider any nonempty $E\subseteq X_b$ and put
\[
 a=\frac{\mu(E)\sqrt b}{K_D},\qquad
 i=\lfloor\log_2(1/a)\rfloor,\qquad A_i=4D\,2^i .
\]
Taking $f=1$ in \eqref{sel:layer} gives $0<a\le1$. On any subset of
$E$ of relative measure at least $1/(2D)$, dividing \eqref{sel:layer}
by the mass of that subset gives \eqref{sel:comparison} with prefactor
at most $2D/a\le A_i$.

Put $\theta_i=\eta_{D-1}(A_i)/(2D^2)$. We select the set $S$ of all
coordinates $r$ with $\mu(r\in S_X\mid E)>\theta_i$. Since the sum
of these conditional probabilities over all coordinates is at most
$Db$, we have
\begin{equation}\label{sel:length}
 |S|\le b U_i,\qquad U_i=D/\theta_i\le C^D 2^{i/2}.
\end{equation}

We claim that on at least half of $E$,
\begin{equation}\label{sel:piece}
 \|R_{j,[n]\setminus S}(x)\|^2\le4 b^j|Q(x)|^2
 \qquad(1\le j\le D).
\end{equation}
Otherwise some order $j$ violates its bound on a fraction greater
than $1/(2D)$ of $E$. Write $E'$ for this violation set and
$\nu=\mu(\cdot\mid E')$, which satisfies \eqref{sel:comparison}
with $A_i$. Keeping the set $S$ chosen on $E$, we associate to each
$j$-set $I$ disjoint from $S$ the polynomial $q_I=D_IQ$ of degree
at most $D-1$ and the event $F_I=\{x:I\cap S_x\ne\varnothing\}$.
By a union bound,
\[
 \nu(F_I)\le
 \frac{\sum_{r\in I}\mu(r\in S_X\mid E)}{\mu(E'\mid E)}
 \le 2Dj\theta_i\le\eta_{D-1}(A_i).
\]
On $E'$ the sum of the $q_I^2$ exceeds $4b^j|Q|^2$, while the terms
with $I\cap S_x=\varnothing$ contribute at most $b^j|Q|^2$.
The ratio in \eqref{sel:array} therefore exceeds $3/4$ throughout
$E'$, contradicting Lemma~\ref{sel:weight} and proving \eqref{sel:piece}
on at least half of $E$.

Start with $E=X_b$ and remove the successful piece in
\eqref{sel:piece}, then repeat on the remainder until it is empty.
The remaining mass falls by at least a factor of two, so each
index $i$ occurs at most once for each $b$. Its piece has mass at most
$K_D2^{-i}/\sqrt b$ and uses at most $bU_i$ coordinates.

For a budget of $B_0\ge1$ coordinates, retain the pieces satisfying
$bU_i\le B_0 2^{-i}/4$. At each $i$, summing $bU_i$ over the retained
dyadic scales $b$ costs at most $B_0 2^{-i}/2$. The union of the
selected sets thus has size at most $B_0$. Summing over the omitted
dyadic scales gives an exceptional mass of at most
\begin{align*}
 \sum_{i\ge0}\sum_{b>B_0 2^{-i}/(4U_i)}
       \frac{K_D2^{-i}}{\sqrt b}
 &\lesssim \frac{K_D}{\sqrt{B_0}}
        \sum_{i\ge0}2^{-i/2}\sqrt{U_i}
 \le \frac{C^D}{\sqrt{B_0}},
\end{align*}
since $2^{-i/2}\sqrt{U_i}\le C^D 2^{-i/4}$ by \eqref{sel:length}.

For $B\ge D$ take $B_0=B/D$, let $S_B$ be the union of the selected
coordinate sets and let $H$ be the union of the retained pieces.
Enlarging each selected set to $S_B$ only decreases the left side
of \eqref{sel:piece}. Since every retained piece has $b\le B_0$,
we obtain the factorial in \eqref{sel:list} from $j!\le D^j$ and
$4b^j\le4(B/D)^j\le(4B)^j/j!$. The exceptional measure is at most
$C^D\sqrt D/\sqrt B$, which has the required form after increasing
$C$. For $1\le B<D$, we may take both $S_B$ and $H$ empty.
\end{proof}

\section{Moments and coefficients of random flips}\label{sec:flip}

In the Walsh kernel estimates of Section~\ref{sec:kernels}, some of the
indices of a monomial are fixed while the remaining indices are summed
out. Taking absolute values before summing could introduce a factor
depending on the dimension. To retain the cancellation in these sums,
we vary the probability of flipping each coordinate and recover the
signed sums as coefficients of a polynomial in that probability.

Fix $d\ge1$ and a real polynomial $P$ of degree at most $d$ that never
vanishes on the Boolean cube. For a set $S\subseteq[n]$ of coordinates
to be held fixed and a flip set $Z\subseteq[n]$, define
\[
 F_x(Z)=\frac{P(x^{Z\setminus S})}{P(x)}-1,
 \qquad z_i=\mathbf{1}_{\{i\in Z\}},\qquad z_I=\prod_{i\in I}z_i .
\]
When $Z=\{i:x_i\ne y_i\}$ and $x,y$ agree on $S$, this gives
$F_x(Z)=P(y)/P(x)-1$. For each $q\in\{1,2\}$, write
\begin{equation}\label{flip:expansion}
 F_x(Z)^q=\sum_{1\le |I|\le qd} c_I(x)z_I,
 \qquad c_V^{(r)}(x)=
     \sum_{\substack{I\supseteq V\\ |I|=r}}c_I(x).
\end{equation}
Here the coefficients depend on $S$ and $q$, which we suppress in the
notation. Since $F_x(\varnothing)=0$ and $F_x$ ignores the coordinates
in $S$, its powers have no constant term and $c_I(x)=0$ whenever
$I\cap S\ne\varnothing$. Let $Z_p$ include each coordinate independently
with probability $p$.

\begin{lemma}\label{lem:flip}
For every real $B\ge1$ there are a fixed set $S_B\subseteq[n]$ and
a set $G_B\subseteq\{-1,1\}^n$ such that
\[
 |S_B|\le B,\qquad \mu(G_B^c)\le C^d/\sqrt B .
\]
For every $x\in G_B$, $h\ge B$ and $S\supseteq S_B$ with $|S|\le h$,
\begin{equation}\label{flip:moment}
 \E\left[\left|\frac{P(x^{Z_p\setminus S})}{P(x)}\right|^4\right]
       \le C^d\qquad\left(0\le p\le\frac1{2h}\right).
\end{equation}
For the same $x,h,S$, the coefficients in \eqref{flip:expansion}
satisfy, for $q\in\{1,2\}$, $1\le r\le qd$ and $0\le v\le r$,
\begin{equation}\label{flip:contraction}
 \left(\sum_{|V|=v}|c_V^{(r)}(x)|^2\right)^{1/2}
       \le C^d h^{r-v/2}.
\end{equation}
At $v=0$ the left side is the absolute value of the sum of all
degree-$r$ coefficients.
\end{lemma}

\begin{proof}
\emph{Step 1. Bound the fourth moment at the interpolation nodes.}
To control both $F_x$ and $F_x^2$ in $L^2$, we need a fourth moment
of the ratio in \eqref{flip:moment}. We can estimate this moment by
applying Theorem~\ref{lem:list} to the multilinear representative $Q$
of $P^2$ and bounding the second moment of $Q$ after the flips.
Take $D=2d$, let $S_B$ be the set supplied by the theorem, and write
$W=[n]\setminus S_B$. For each derivative order define
\[
 U_j(y)=(D_IQ(y))_{I\subseteq W,\ |I|=j}
       \quad (0\le j\le D),\qquad U_0(y)=Q(y).
\]
The theorem gives a common set $H$ with $\mu(H^c)\le C^D/\sqrt B$ on which
\begin{equation}\label{flip:raw}
 \|U_j(y)\|^2\le \frac{(4B)^j}{j!}|Q(y)|^2
       \qquad (0\le j\le D).
\end{equation}
We first restrict $w=Bp$ to the $2D+1$ nodes in
\eqref{sel:interpolation} so that we can choose the same good set
of starting points for all these flip rates. For each such $p$, let
$X\sim\mu$ be independent of $Z_p$ and put $Y=X^{Z_p\cap W}$.
Since $Y$ is uniform and $p\le1/(2B)$, the bound on $\mu(H^c)$
and Lemma~\ref{lem:change} give
\[
 \Pr\{Y\notin H\ \text{or}\ |Q(Y)|>2|Q(X)|\}
       \le C^D/\sqrt B .
\]
Let $G_B$ consist of the points $x$ at which the conditional probability
of this event given $X=x$ is at most $1/4$ at every node. Applying
Markov's inequality at each node and taking a union bound gives
$\mu(G_B^c)\le 4(2D+1)C^D/\sqrt B\le C_1^d/\sqrt B$.

Fix $x\in G_B$ and one node, and condition on $X=x$. The estimates
on $H$ control the derivatives with conditional probability at least
$3/4$, but the remaining outcomes could still contribute to the second
moment. To bound their contribution, we use the derivatives of order
$j+1$ to control the variance at order $j$. Write
$M_j=\E[\|U_j(Y)\|^2]$, $M_{D+1}=0$ and
$V_j=\E[\|U_j(Y)-\E[U_j(Y)]\|^2]$. For $0\le j\le D$ we claim that
\begin{equation}\label{flip:variance}
 V_j\le 4p(1-p)(j+1) M_{j+1}.
\end{equation}
Indeed, the coordinates of $Y$ in $W$ are independent under this
conditioning. Expanding $U_j(Y)$ in products of centered, normalized
coordinates shows that the sum of the expected single-coordinate
conditional variances counts the squared norm of each coefficient
indexed by a nonempty set $J$ exactly $|J|$ times. It therefore
dominates $V_j$. For an entry $D_IQ$, multilinearity gives conditional
variance $4p(1-p)|D_{I\cup\{i\}}Q|^2$ in coordinate $i\in W\setminus I$
and zero in coordinates of $I$. Summing over $I$ and $i$ counts each
$(j+1)$-set exactly $j+1$ times, proving \eqref{flip:variance}.

On the event $Y\in H$ and $|Q(Y)|\le2|Q(x)|$, which has conditional
probability at least $3/4$, \eqref{flip:raw} gives
$\|U_j(Y)\|^2\le 4(4B)^j|Q(x)|^2/j!$. To bound the mean we use
\[
 \|\E[U_j(Y)]\|^2
    \le 2\|U_j(Y)\|^2+2\|U_j(Y)-\E[U_j(Y)]\|^2 .
\]
Averaging over this event bounds the second term on the right by
$8V_j/3$. Adding $V_j$ to the resulting bound on the squared mean
and applying \eqref{flip:variance} yields
\[
 M_j\le C\,\frac{(4B)^j}{j!}|Q(x)|^2+Cp(j+1)M_{j+1}.
\]
Iterating from $j=0$ introduces the factor $1\cdot2\cdots j$ at
order $j$, which cancels the $1/j!$ supplied by Theorem~\ref{lem:list}
in \eqref{flip:raw}. Consequently, even at the largest node $Bp=1/2$
we obtain
\[
 M_0\le C|Q(x)|^2\sum_{j=0}^D (4CpB)^j
      \le C_2^d |Q(x)|^2 .
\]

\smallskip
\noindent\emph{Step 2. Extend the bound to all flip rates and larger deletion sets.}
For fixed $x$, the square $Q(x^{Z_p\cap W})^2$ has multilinear degree
at most $2D$ in the flip indicators. Since $\E[z_I]=p^{|I|}$, its
expectation $M_0$ is a polynomial of degree at most $2D$ in $w=Bp$.
By \eqref{sel:interpolation}, the sum of the absolute values of its
coefficients is at most $C^d|Q(x)|^2$. This bounds $M_0$ throughout
$0\le Bp\le1/2$ and proves \eqref{flip:moment} for $S=S_B$ and $h=B$.

The two endpoints of a kernel may require different sets of fixed
coordinates, so we need the same estimate after enlarging $S_B$.
Take $h\ge B$ and $S\supseteq S_B$ with $|S|\le h$. For
$p\le1/(2h)\le1/(2B)$, the event of no flip in $S\setminus S_B$
has probability at least
$1-p|S\setminus S_B|\ge1/2$. Conditioning on this event leaves the
law of the flips outside $S$ unchanged. Since the fourth power is
nonnegative, its conditional expectation is at most twice the original
bound, with no further restriction on $x$.

\smallskip
\noindent\emph{Step 3. Recover the signed sums by centering the flip indicators.}
For $0<p\le1/(2h)$, \eqref{flip:moment} implies
$\E[|F_x(Z_p)|^{2q}]\le C^d$ for $q=1,2$. Substituting $z_i=p+(z_i-p)$
in \eqref{flip:expansion} groups together all monomials containing a
given set $V$. In fact, a monomial $z_I$ contributes $p^{|I|-|V|}$
to the coefficient of $\prod_{i\in V}(z_i-p)$ exactly when $I\supseteq V$.
These centered products are orthogonal, with squared norms
$[p(1-p)]^{|V|}$. Keeping only those of order $v$ gives
\[
 [p(1-p)]^v\sum_{|V|=v}
 \left|\sum_{r=\max(1,v)}^{qd}p^{r-v}c_V^{(r)}(x)\right|^2
 \le C^d .
\]
To separate the different degrees $r$, view the vector of inner sums
as a polynomial of degree at most $2d$ in $w=hp$. At the $2d+1$
interpolation nodes we have $p(1-p)\ge1/(8h)$, so the vector has
norm at most $C^d h^{v/2}$ there, absorbing $8^{v/2}$ into $C^d$
since $v\le2d$. Applying \eqref{sel:interpolation} to the vector
bounds the norm of its $w^{r-v}$ coefficient,
$(h^{v-r}c_V^{(r)}(x))_{|V|=v}$, by $C^d h^{v/2}$ after increasing
$C$. Multiplication by $h^{r-v}$ gives \eqref{flip:contraction}.
\end{proof}

\section{Walsh kernels across a threshold}\label{sec:kernels}

We estimate two kernels across a threshold. The first controls
the mass that a Walsh cutoff assigns to incorrect patterns. The
second controls the normalization error after squaring. Both estimates
use the same cancellation. Translating both Walsh indices by a common set preserves
their symmetric difference, so each flip monomial of degree \(s\)
produces an \(s\)th finite difference of the cutoff symbols. This
leaves the signed coefficient sums controlled by Lemma~\ref{lem:flip}.

\subsection{The two kernels}

Call a positive measure \(\rho\) on the Boolean cube square-dominated
through \(k\) if \(\rho(q^2)\le \mu(q^2)\) for all real polynomials
\(q\) of degree at most \(k\). Let \(\Lambda\) be a real linear
functional on polynomial functions of degree at most \(2k\) on the
Boolean cube, satisfying
\begin{equation}\label{ker:functional}
       0\le \Lambda(q^2)\le \mu(q^2)
       \qquad (\deg q\le k).
\end{equation}
Define its matrix on the Walsh characters through degree \(k\) by
\[
     T_{R,L}=\Lambda(\chi_{R\triangle L}),
     \qquad |R|,|L|\le k .
\]
The quadratic form bounds in \eqref{ker:functional} give
\(0\preceq T\preceq I\) by Walsh orthogonality.

Put \(m=\lfloor k/8\rfloor\). We use a function
\(\psi\colon\R\to[0,1]\) equal to one on \((-\infty,1]\) and zero
on \([2,\infty)\), with
\[
          \|\psi^{(j)}\|_\infty\le (Cd)^j
             \qquad (1\le j\le 2d).
\]
For instance, convolve the indicator of \((-\infty,3/2]\) with
\(2d+2\) uniform densities on centered intervals of length \(1/(8d+8)\).
The total displacement is at most \(1/8\). For the derivative of
order \(j\), differentiate \(j\) distinct densities, whose derivatives
are signed measures of total variation \(16d+16\). The remaining
convolutions ensure continuity.

Write \(a(L)=\psi(|L|/m)\) when \(m>0\), and
\(a(L)=\mathbf{1}_{\{L=\varnothing\}}\) when \(m=0\). Let \(A\) be the
Walsh multiplier with symbol \(a\) and kernel \(K\) against \(\mu\).
Applying \(\Lambda\) in the variable \(z\) to \(K(z,y)K(z,x)\) gives
the second kernel \(K_T\), since \(\chi_R\chi_L=\chi_{R\triangle L}\).
Explicitly,
\begin{align}
 K(y,x)&=\sum_{|L|\le k}a(L)\chi_L(y)\chi_L(x),
       \label{ker:ordinary}\\
 K_T(y,x)&=\sum_{|R|,|L|\le k}
           a(R)a(L)T_{R,L}\chi_R(y)\chi_L(x).
       \label{ker:moment}
\end{align}
In particular, \(A1=1\) and \(A\) has range in degree at most \(2m\).
Thus \(K(z,y)K(z,x)\) lies in the domain of \(\Lambda\) as a polynomial
in \(z\).

Write \(\mathcal K\) for either kernel and use \eqref{ker:moment}
with an output symbol \(a_{\rm out}(R)\) in place of \(a(R)\).
For \(K_T\) take \(a_{\rm out}=a\). To obtain \(K\), set \(T=I\)
and take \(a_{\rm out}(R)=\psi(|R|/m-1)\) when \(m>0\).
This symbol equals one on the support of \(a\) and vanishes from
\(3m\) on, so the product on the diagonal is \(a\). For \(m=0\)
we can use \(a_{\rm out}=a\) in both cases.

For square-dominated endpoint measures \(\rho_x,\rho_y\), let
\(\|\cdot\|_{\op}\) for a kernel denote its operator norm from
\(L^2(\rho_x)\) to \(L^2(\rho_y)\), integrating the input against
\(\rho_x\). Throughout, inputs and outputs take values in a
finite-dimensional real or complex Hilbert space. For either endpoint
measure \(\rho\), synthesis
\[
        (u_L)_{|L|\le k}\longmapsto
                       \sum_{|L|\le k} u_L\chi_L
\]
is a contraction from the Hilbert direct sum to \(L^2(\rho)\).
This follows by square domination in each component, also for the
real and imaginary parts separately. Its adjoint, Walsh analysis
against \(\rho\), is a contraction as well. Thus
\(\|\mathcal K\|_{\op}\le1\) by factoring through analysis, the
two diagonal symbols and \(T\), and synthesis. The same argument
works on any direct sum of copies of \(T\). In particular the
endpoint measures can be chosen independently of \(\Lambda\).

\subsection{Estimates on the good sets}

Fix a real polynomial \(P\) of degree at most \(d\ge1\) that never
vanishes on the Boolean cube, and write
\[
            J(y,x)=\mathbf{1}_{\{P(y)P(x)<0\}} .
\]
Products such as \(\mathcal K J\) are pointwise products of kernels.
Restricting any kernel to \(J=1\) increases its norm by at most a
factor two, by splitting into the two opposite-sign rectangles.
Use the sets \(G_B\) and lists \(S_B\) of Lemma~\ref{lem:flip}.
Fix a sufficiently large absolute constant \(A_0\) and put
\begin{equation}\label{ker:scale}
                       K_0=\frac{k}{(A_0 d)^{A_0}} .
\end{equation}
The scale \(K_0\) limits the sizes of the lists. The Walsh analysis
and synthesis still use the full degree \(k\).

\begin{lemma}\label{ker:good}
Suppose \(1\le B\le B'\le K_0\). For either kernel and all the
endpoint measures above,
\begin{align}
 \|\mathcal K J\,\mathbf{1}_{G_B}(x)\|_{\op}
       &\le C^d \sqrt{B/K_0},\label{ker:one}\\
 \|\mathbf{1}_{G_{B'}}(y)\,\mathcal K J\,\mathbf{1}_{G_B}(x)\|_{\op}
       &\le C^d B'/K_0.\label{ker:both}
\end{align}
\end{lemma}

\begin{proof}
We use \(S=S_B\) and \(h=B\) in \eqref{ker:one}. For
\eqref{ker:both} use \(S=S_B\cup S_{B'}\) and \(h=2B'\).
Thus \(|S|\le h\) and \eqref{flip:contraction} holds at the
indicated good endpoints with this common \(S,h\). Choose \(A_0\)
large enough that \(K_0\ge1\) implies \(k\ge1000(d+1)\) and
\(K_0\le k/100\).

\smallskip
\noindent\emph{Step 1. Restrict to pairs that agree on \(S\).}
For \(Z=\{i:x_i\ne y_i\}\), put \(z_I=\mathbf{1}_{\{I\subseteq Z\}}\)
and \(\Delta_S=\mathbf{1}_{\{Z\cap S=\varnothing\}}\). The identity
\[
          \Delta_S=2^{-|S|}\sum_{U\subseteq S}\chi_U(x)\chi_U(y)
\]
shows that multiplying by \(\Delta_S\) averages the simultaneous shifts
of both frequency indices by \(U\subseteq S\), where a shift means
symmetric difference. The expansion of the flip monomials below
adds at most \(2d\) coordinates to such a shift. Since the symbols
vanish from \(3m\) on and \(3m+h+2d<k\), both the original and
the translated indices of every contributing term have size at most
\(k\). The common shift preserves \(R\triangle L\), so
\[
                   T_{R\triangle U,L\triangle U}=T_{R,L}.
\]
The identity also holds for \(T=I\). Only the two symbols change.
Subtracting one symbol at a time gives two separated products, in
each of which the difference has supremum norm at most \(Cd|U|/k\)
by the first derivative bound and \(m\asymp k\). The other symbol
has norm at most one, so averaging over \(U\) yields
\begin{equation}\label{ker:meeting}
             \|\mathcal K(1-\Delta_S)\|_{\op}\lesssim d h/k.
\end{equation}
We can impose the endpoint and sign restrictions after this estimate.

\smallskip
\noindent\emph{Step 2. Express a sign change in terms of relative changes.}
Write \(F_x=F_x(Z)\) as in Lemma~\ref{lem:flip}, and define \(F_y\)
by reversing the roles of \(x,y\). On \(\Delta_S J=1\) we have
\(w=P(y)/P(x)<0\), so \(F_x=w-1\) and \(F_y=w^{-1}-1\).
With a bound on the coefficients at \(x\) alone, we can use
\(1=-F_x+w\) and write the remainder \(w\) as a multiple of \(F_x^2\).
With bounds at both endpoints, we can instead use one factor from
each to gain a full power of \(h/k\). The two expansions use the same
coefficient up to sign,
\begin{equation}\label{ker:identities}
     1=-F_x+\frac{w}{(w-1)^2}F_x^2,
     \qquad
     1=\frac{-w}{(w-1)^2}F_x F_y .
\end{equation}
The sign condition gives \(|w-1|=1+|w|\). In the variable
\(t=\log|w|\), the coefficient \(-w/(w-1)^2\) therefore equals
\(\phi(t)=e^t/(1+e^t)^2\). Both \(\phi\) and \(\phi''\) are
integrable, and \(\phi,\phi'\) tend to zero at both ends.
Two integrations by parts give
\(|\widehat\phi(\xi)|\lesssim(1+\xi^2)^{-1}\).
Fourier inversion therefore represents this coefficient as an
integral of
\[
                         |P(y)|^{i\xi}|P(x)|^{-i\xi}
\]
against a measure of absolutely bounded total variation.
Multiplying the input and output by these factors preserves their
norms. By \eqref{ker:identities} and the two sign rectangles it
suffices to bound the kernels
\[
    \mathcal K \Delta_S F_x^q\quad(q=1,2),\qquad
    \mathcal K \Delta_S F_x F_y ,
\]
with the indicated good-set restrictions.

\smallskip
\noindent\emph{Step 3. Turn flip monomials into finite differences.}
Expand the polynomial at \(x\) in \(z_I\) and the one at \(y\)
in \(z_{I'}\) using \eqref{flip:expansion}. For the first two
kernels take the factor at \(y\) to be the constant one, with only
the empty list. Write \(r=|I|\), \(r'=|I'|\). In the first case
\(1\le r\le 2d\), \(r'=0\), and in the last case
\(1\le r,r'\le d\). Every position lies outside \(S\).
Write \(c_I(x)\) and \(c_{I'}(y)\) for the respective coefficients,
using the contractions \(c_V^{(r)}(x)\) and \(c_V^{(r')}(y)\)
of \eqref{flip:contraction}. For the constant factor use
\(c_\varnothing(y)=c_\varnothing^{(0)}(y)=1\).

Use ordered lists of distinct indices in each expansion and divide
by \(r!\,r'!\). Fix the matching of positions that coincide between
the two lists, with \(\ell\) such matches. The union \(H=I\cup I'\)
has size \(s=r+r'-\ell\). Since \(z_Iz_{I'}=z_H\), after fixing a
shift \(U\subseteq S\) from \(\Delta_S\) the new product of symbols is
\begin{equation}\label{ker:difference}
   2^{-s}\sum_{V\subseteq H}(-1)^{|V|}
      a_{\rm out}(R\triangle U\triangle V)
      a(L\triangle U\triangle V).
\end{equation}
Indeed, expand \(z_H=\prod_{i\in H}\frac{1-x_i y_i}{2}\) and
translate the frequency indices by \(U\triangle V\).
The factor multiplying \eqref{ker:difference} for a fixed pair of lists
and frequencies, before the ordering denominators, is
\[
              c_I(x)c_{I'}(y)\chi_R(y)\chi_L(x)T_{R,L}.
\]

Fix the two membership bits in \(R,L\) of each of the \(s\)
positions. Shifting at \(i\in H\) translates the two cardinalities
\(|R\triangle U|,|L\triangle U|\) by
\(1-2\mathbf{1}_{\{i\in R\}}\) and \(1-2\mathbf{1}_{\{i\in L\}}\), respectively,
since \(H\cap U=\varnothing\). Thus \eqref{ker:difference} is a
mixed difference of order \(s\) with fixed steps. For translations
\(\tau_1,\tau_2\) on the two arguments use
\[
 fg-(\tau_1 f)(\tau_2 g)
                =(f-\tau_1 f)g+(\tau_1 f)(g-\tau_2 g).
\]
Iterating gives at most \(2^s\) separated products. A factor with
\(j\) unit differences has supremum norm at most \((Cd/k)^j\),
by the derivative bound and integration along the steps. Hence the
product of the two supremum norms is at most \((Cd/k)^s\).
The cutoffs are defined on the whole real line, so the same bound
holds when evaluating a formal pattern at arbitrary cardinalities.

Sum over membership patterns, multiplying each by its indicator.
Expand every absence indicator as one minus a membership indicator.
This creates at most \(C^s\) terms in total, including the preceding
separation. Each position now requires membership in \(R\), in \(L\),
in both, or has no requirement. Apart from these requirements the
separated factors depend on the formal pattern, the shift \(U\) and
the two cardinalities separately. They are independent of the names
of the indices in the lists.

\smallskip
\noindent\emph{Step 4. Separate the two lists by inclusion--exclusion.}
To use the signed sums in \eqref{flip:contraction}, we need to sum
the free indices of each list independently. Keep the \(\ell\)
original matches and impose the remaining inequalities between
positions exclusive to different lists by expanding the product of
the factors \(1-\mathbf{1}_{\{i=j\}}\). Since the indices within
each list remain distinct, the extra equalities in any nonzero
term form a partial matching. Denote its size by \(c\).

Step 3 has already replaced the Walsh shifts by separated order-\(s\)
differences whose cutoffs are defined on \(\R\) and do not depend on
the index names. Extending this separated formula to coinciding
indices therefore keeps the order \(s\), the bound \((Cd/k)^s\) and the same matrix
\(T\), while the product of \(1-\mathbf{1}_{\{i=j\}}\) cancels every
extended term in the total sum. An extra equality identifies two
positions and takes the union of their membership requirements.

Write \(W\) for the tuple of \(\ell+c\) shared indices. Keep them
on both sides even when they have no membership requirement. Of
the remaining exclusive positions, let \(v_x,v_y\) count those with
a requirement in the respective lists. All other positions can
now be summed independently in the two lists. For example, fixing
the retained \(x\)-indices as a set \(V\), the sum over the free
positions in that list is exactly
\[
                  (r-|V|)!\, c_V^{(r)}(x).
\]
Every completion occurs in all orders, and the coefficients vanish
on sets meeting \(S\). Summing before taking absolute values lets us
apply \eqref{flip:contraction} at the corresponding good endpoints.
Up to the factorials and the multiplicities of orderings, the two
Euclidean norms of the resulting arrays are bounded by
\begin{equation}\label{ker:arrays}
        C^d h^{r-(\ell+c+v_x)/2},
        \qquad C^d h^{r'-(\ell+c+v_y)/2},
\end{equation}
respectively. For the constant factor the second bound holds everywhere.

\smallskip
\noindent\emph{Step 5. Bound each term by Walsh analysis at both endpoints.}
Split the \(v_x\) positions into a tuple \(I_0\) requiring only
\(L\) and a tuple \(I_1\) requiring \(R\), possibly also \(L\).
Split the \(v_y\) positions into \(J_0\) requiring only \(R\) and
\(J_1\) requiring \(L\), possibly also \(R\). A subscript \(L\)
or \(R\) on a parenthesized tuple denotes the subtuple with that
requirement. Pair the kernel against test functions \(u(x)\) and
\(v(y)\) of unit \(L^2\) norm supported on the prescribed endpoint sets.

For clarity, suppress the ordering factors and the separated
diagonal symbols. On copies indexed by \((W,I_1,J_1)\), the vectors
paired through \(T\) have entries
\begin{align*}
 \mathcal U_{L,W,I_1,J_1}
   &=\mathbf{1}_{\{(W)_L,(I_1)_L,J_1\subseteq L\}}
     \sum_{I_0\subseteq L}
        \int\chi_L(x)c^{(r)}_{W,I_1,I_0}(x) u(x)\,d\rho_x(x),\\
 \mathcal V_{R,W,I_1,J_1}
   &=\mathbf{1}_{\{(W)_R,(J_1)_R,I_1\subseteq R\}}
     \sum_{J_0\subseteq R}
        \int\chi_R(y)c^{(r')}_{W,J_1,J_0}(y) v(y)\,d\rho_y(y).
\end{align*}
Tuple inclusion means membership of every entry. A coefficient
with a repeated index in its own list is zero, and its subscript
otherwise denotes the union of the displayed tuples. All list
indices avoid \(S\). There are no further exclusions between the
two exclusive lists. Consequently these vectors implement exactly
the required sums, with the \(R,L\) restrictions imposed on their
respective sides.

In the squared norm of \(\mathcal U\), Cauchy--Schwarz for the sum over
\(I_0\) costs at most \(k^{|I_0|}\). The tuple \(J_1\) does not
occur in the coefficient and must lie in \(L\), so its choices
cost at most \(k^{|J_1|}\). Drop any remaining membership
restrictions in the sum of squares. Apply the analysis contraction
for \(\rho_x\) at each fixed \(W,I_1,I_0\) and then the first
bound in \eqref{ker:arrays}. The analogous calculation for \(\mathcal V\)
uses \(\rho_y\). Including the multiplicities in these norms gives
\begin{align*}
 \|\mathcal U\|_2^2
 &\le C^d s!\, k^{|I_0|+|J_1|} h^{2r-\ell-c-v_x},\\
 \|\mathcal V\|_2^2
 &\le C^d s!\, k^{|J_0|+|I_1|} h^{2r'-\ell-c-v_y}.
\end{align*}
Here each retained set of coefficient indices has at most \(s!\)
orderings. The factorials from the free completions are still
suppressed. The indices in \(W\) cost no power of \(k\), since they
are coefficient indices on both sides of the same copy of \(T\).

Apply the contraction \(T\) separately on each copy and use the
supremum norms of the two diagonal factors. The powers of \(k,h\)
in the bound are
\begin{equation}\label{ker:powers}
      k^{-s+(v_x+v_y)/2}h^{s-c-(v_x+v_y)/2}
              =(h/k)^{s-(v_x+v_y)/2}h^{-c}.
\end{equation}
For a single good endpoint, \(s=r\) and the exponent of \(h/k\)
is at least \(s/2\). For two good endpoints,
\(v_x+v_y\le r+r'-2\ell-2c\le s\), so this exponent is at least
\(s/2\) and at least \((r+r')/2+c\ge1\).

\smallskip
\noindent\emph{Step 6. Sum over the orders of the differences.}
Counting at the actual order \(s\) keeps the dependence on \(d\)
exponential. Since both lengths are at most \(s\), each of the
initial and additional matchings has at most \((s+1)^s\) possibilities.
Indeed, each position in the first list can be unmatched or assigned
a partner.
The two free completion factors are each at most \(s!\). Including
the ordering multiplicities, the choices of lengths, the membership
expansion and the derivative bounds, all factors besides \(C^d\)
and \eqref{ker:powers} are at most \((Cd)^{C_1s}\) for an absolute
\(C_1\). The initial ordering denominators can only decrease this
bound. The average over \(U\subseteq S\) costs no extra factor.
Thus, using \(h\ge1\) and \(h/k\le1\), the contributions at order
\(s\) to the two respective bounds are at most
\[
     C^d(Cd)^{C_1s}(h/k)^{s/2},
     \qquad
     C^d(Cd)^{C_1s}(h/k)^{\max(1,s/2)} .
\]
For either exponent \(\beta\) write
\((h/k)^\beta=(h/K_0)^\beta(A_0d)^{-A_0\beta}\).
Since \(h/K_0\le2\), we may extract \((h/K_0)^{1/2}\) in the
first estimate and \(h/K_0\) in the second, at additional cost at
most \(2^s\). Choose \(A_0\) so large that
\[
           \sum_{s\ge1}2^s(Cd)^{C_1s}(A_0d)^{-A_0s/2}\le1
                              \qquad(d\ge1).
\]
This absorbs all the order-dependent factors. The bound
\eqref{ker:meeting} is within the same estimates. Substituting the
two choices of \(h\) proves \eqref{ker:one} and \eqref{ker:both}.
\end{proof}

\subsection{Summation over scales}

\begin{proposition}\label{prop:kernel}
Let \(P\) be a nonvanishing real polynomial of degree at most
\(d\ge1\), and \(J(y,x)=\mathbf{1}_{\{P(y)P(x)<0\}}\).
For \(k\ge1\), let \(u,v\) be test functions with values in a
finite-dimensional Hilbert space and pointwise norm at most one.
Every positive measure \(\lambda\) square-dominated
through \(k\) satisfies
\begin{equation}\label{ker:wrong}
 \int \left\|\int K(y,x)J(y,x)u(x)\,d\mu(x)\right\|^2d\lambda(y)
                       \le \frac{C^d}{\sqrt k}.
\end{equation}
For every functional \(\Lambda\) as in \eqref{ker:functional},
\begin{equation}\label{ker:bilinear}
 \left|\iint K_T(y,x)J(y,x)
              \langle v(y),u(x)\rangle\,d\mu(x)\,d\mu(y)\right|
                       \le \frac{C^d}{\sqrt k}.
\end{equation}
\end{proposition}

\begin{proof}
For \(K_0<1\), the unrestricted contraction and the two sign
rectangles suffice, since \(\sqrt k<(A_0d)^{A_0/2}\le C^d\).
Assume \(K_0\ge1\). For dyadic \(B=1,2,4,\ldots\) through \(K_0\),
let \(X_B\) consist of the points in \(G_B\) that did not belong
to any earlier good set. Assign the remaining points to a terminal
piece \(X_\partial\) of scale \(K_0\). Below, sums over \(B\)
count this scale again if \(K_0\) is dyadic. Each piece \(X\) of
scale \(B\), including the terminal piece, satisfies
\begin{equation}\label{ker:mass}
                          \mu(X)\le C^d B^{-1/2}.
\end{equation}
Indeed use the failure probability in Lemma~\ref{lem:flip} at the
preceding dyadic scale, or at the last tested scale for the terminal
piece. At \(B=1\) use the bound one.

For \eqref{ker:wrong}, apply \eqref{ker:one} with
\(\rho_x=\mu,\rho_y=\lambda\) and add the norms over the pieces.
The terminal piece uses the unrestricted bound two.
By \eqref{ker:mass} the resulting norm is at most
\[
             C^d\sum_B (B/K_0)^{1/2} B^{-1/4}
                           \le C^d K_0^{-1/4}.
\]
This argument needs the mass estimate only at the uniform input.

For \eqref{ker:bilinear}, both measures are uniform. By symmetry of
\(K_T J\) it suffices to sum absolute bounds for pairs of pieces at
scales \(B\le B'\), ordering the terminal piece last in a tie.
Using \eqref{ker:one}, \eqref{ker:both} and \eqref{ker:mass},
the contribution of a pair is at most
\[
       C^d (BB')^{-1/4}
              \min\big\{(B/K_0)^{1/2},\, B'/K_0\big\}.
\]
When only the larger piece is terminal, the minimum is the first
term and \eqref{ker:one} suffices. For two terminal pieces the
minimum is one, so the unrestricted estimate applies.

Using the first bound alone would give \(C^d K_0^{-1/2}\) at
every diagonal pair \(B=B'\), losing a logarithm in the sum over
scales. Apply \(\min\{\alpha,\beta\}\le\alpha^{3/4}\beta^{1/4}\)
to the two terms in the minimum. The exponent \(1/4\) on the
second term cancels the factor \((B')^{-1/4}\) from the mass
estimate while leaving a positive power of \(B\), since
\[
 (BB')^{-1/4}(B/K_0)^{3/8}(B'/K_0)^{1/4}
 = K_0^{-5/8}B^{1/8}.
\]
Both dyadic sums are now geometric. Summing first over \(B\le B'\)
and then over \(B'\) gives at most
\[
            C^d K_0^{-5/8}\sum_{B'}(B')^{1/8}
                        \le C^d K_0^{-1/2}.
\]
Squaring the norm bound for \eqref{ker:wrong} gives the same order.
Finally \(\sqrt{k/K_0}=(A_0d)^{A_0/2}\le C^d\), which proves both
claims.
\end{proof}

\section{A common certificate for all sign patterns}\label{sec:certificates}

Proposition~\ref{prop:kernel} has no dependence on the dimension of
its target space. We apply it in $\R^\Omega$ to the vector $e(x)$ with
coordinates $e_\omega(x)=\mathbf{1}_{\{\sigma(x)=\omega\}}$, thereby
avoiding a factor of $3^M$.

\subsection{Errors in the sign pattern and in the normalization}

Apply the Walsh multiplier $A$ of \eqref{ker:ordinary} to each
coordinate of $e$. Squaring the resulting polynomials gives
nonnegative entries, but their sum may differ from one. Write
\[
   z=Ae,\qquad H(y)=\sum_{\omega\ne\sigma(y)}z_\omega(y)^2,\qquad
   R(y)=\|z(y)\|^2-1.
\]
Here $H$ is the total mass assigned to incorrect patterns, while
$R$ is the signed error in the total mass. Each $z_\omega$ has
degree at most $k$, so $R$ has degree at most $2k$. The index
excluded from the sum defining $H$ depends on $y$, so we have
no such degree bound for $H$. We therefore test $H$ against
measures and $R$ against linear functionals on low-degree polynomials.

Let $C_*$ be the absolute constant in Proposition~\ref{prop:kernel}
and put $\delta=2M C_*^d/\sqrt k$.

\begin{lemma}\label{cert:errors}
For every positive measure $\lambda$ square-dominated through $k$,
and every linear functional $\Lambda$ satisfying \eqref{ker:functional},
\[
           \lambda(H)\le\delta,\qquad |\Lambda(R)|\le\delta.
\]
\end{lemma}

\begin{proof}
For each $i$, choose $\eta_i>0$ smaller than every nonzero value of
$|P_i|$ on the Boolean cube, taking $\eta_i=1$ if $P_i$ vanishes
identically. The signs of $P_i-\eta_i$ and $P_i+\eta_i$ encode the
three possible signs of $P_i$. Write $f_1,\ldots,f_{2M}$ for the
resulting binary signs, in order, and set
$J_j(y,x)=\mathbf{1}_{\{f_j(y)\ne f_j(x)\}}$.
Each $f_j$ is the sign of a nonvanishing polynomial of degree at most
$d$, as required in Proposition~\ref{prop:kernel}.

For fixed $y$ and $j$, the vector
\[
       v_j(y)=\int K(y,x)J_j(y,x)e(x)\,d\mu(x)
\]
retains precisely the coordinates of $z(y)$ whose patterns disagree
with $\sigma(y)$ on bit $j$. Indeed, $J_j(y,x)$ is constant on each
set $\{x:\sigma(x)=\omega\}$, and an unattained pattern has
$z_\omega=0$. Every incorrect pattern differs in at least one bit,
so $H(y)\le\sum_{j=1}^{2M}\|v_j(y)\|^2$. Integrating against
$\lambda$ and applying \eqref{ker:wrong} with $u=e$ gives
$\lambda(H)\le\delta$.

For the normalization error, applying $\Lambda$ in the variable $w$
to $K(w,y)K(w,x)$ gives $K_T(y,x)$ by \eqref{ker:moment}.
Expanding $\|Ae\|^2-(A1)^2$ and using $A1=1$ yields
\begin{equation}\label{cert:normal}
 \Lambda(R)=
  \iint K_T(y,x)\big(\langle e(y),e(x)\rangle-1\big)
                                   \,d\mu(x)\,d\mu(y).
\end{equation}
The factor in parentheses is minus the indicator of distinct sign
patterns. Since $K_T$ can change sign, we cannot replace this
indicator by the upper bound $\sum_j J_j(y,x)$ inside the integral.
An exact decomposition counts each pair only at its first differing bit.

Let $b_j(x)$ be the coordinate unit vector indexed by the prefix
$(f_1(x),\ldots,f_{j-1}(x))$, with $b_1(x)=1$. The inner product
$\langle b_j(y),b_j(x)\rangle$ equals one if all earlier bits agree
and zero otherwise. Thus
\[
     \mathbf{1}_{\{\sigma(y)\ne\sigma(x)\}}=
     \sum_{j=1}^{2M}J_j(y,x)\langle b_j(y),b_j(x)\rangle.
\]
Although there are up to $2^{j-1}$ prefixes, the entire $j$th term
in \eqref{cert:normal} requires just one application of
\eqref{ker:bilinear} with $u=v=b_j$, since $\|b_j(x)\|=1$.
Summing the $2M$ bounds gives $|\Lambda(R)|\le\delta$.
\end{proof}

\subsection{Two applications of semidefinite duality}

To correct the total mass, we will subtract $R$ from one coordinate.
A pointwise majorant in $\Sigma_k$ suffices for $H$. For $R$ we
seek a polynomial $U$ such that $U-R$ and $U+R$ are sums of
squares. This gives both $U\ge |R|$ and a sum-of-squares
representation of the corrected upper polynomials in Theorem~\ref{thm:main}.

Write $\mathcal P_j$ for the space of polynomial functions of degree at
most $j$ on the Boolean cube. For the column of Walsh characters
$b(x)=(\chi_L(x))_{|L|\le k}$, set
$\mathcal B(Z)(x)=b(x)^\top Z b(x)$. Walsh orthogonality gives
\[
  \Sigma_k=\{\mathcal B(Z):Z\succeq0\},\qquad
  \mu(\mathcal B(Z))=\tr Z.
\]
Every character of degree at most $2k$ is the product of two
characters of degree at most $k$. Thus $\mathcal B$ maps the space
of symmetric matrices onto $\mathcal P_{2k}$.

\begin{lemma}\label{cert:gram}
There are $U,V\in\Sigma_k$ satisfying
\[
     V\ge H,\qquad U+R,U-R\in\Sigma_k,\qquad
     \mu(V)\le\delta,\qquad\mu(U)\le2\delta.
\]
\end{lemma}

\begin{proof}
To find $V$, minimize $\tr Z$ over $Z\succeq0$ subject to the
pointwise constraints $\mathcal B(Z)(x)\ge H(x)$. Assigning
a nonnegative multiplier $\lambda(x)$ to each constraint gives
the dual problem
\[
   \max_{\lambda\ge0}\ \lambda(H)
     \quad\text{subject to}\quad
           \sum_x\lambda(x)b(x)b(x)^\top\preceq I .
\]
Testing the matrix inequality on a vector $a$ gives
$\lambda(q^2)\le\mu(q^2)$ for $q=a^\top b$, so the feasible measures
are exactly those square-dominated through $k$. Both problems are
strictly feasible, using a sufficiently large multiple of the identity
in the primal and $\mu/2$ in the dual. By semidefinite
duality~\cite{VB} and Lemma~\ref{cert:errors}, the primal attains
its minimum at a matrix $Z$ with $\tr Z\le\delta$.
Taking $V=\mathcal B(Z)$ gives the first majorant.

For $U$, represent $U+R$ and $U-R$ by two Gram matrices.
Their difference represents $2R$, while their average represents
$U$. This gives the optimization problem
\[
  \min_{Z_+,Z_-\succeq0}\ \frac{\tr Z_++\tr Z_-}{2}
        \quad\text{subject to}\quad
      \mathcal B(Z_+)-\mathcal B(Z_-)=2R .
\]
Surjectivity of $\mathcal B$ gives a symmetric solution of the equality.
Adding a common large multiple of the identity to both matrices makes
them positive definite. Since the constraint is a polynomial identity,
its multiplier is a linear functional $F$ on $\mathcal P_{2k}$.
The Lagrangian is
\[
  2F(R)+(\mu/2-F)(\mathcal B(Z_+))
        +(\mu/2+F)(\mathcal B(Z_-)).
\]
Its infimum over positive semidefinite matrices is finite exactly when
$\Lambda_\pm=\mu/2\pm F$ are nonnegative on $\Sigma_k$.
The dual imposes no requirement that these functionals come from
positive measures. Their sum is $\mu$, so each satisfies
\eqref{ker:functional}, and
Lemma~\ref{cert:errors} bounds the dual objective by
\[
  2F(R)=\Lambda_+(R)-\Lambda_-(R)\le 2\delta.
\]
The dual is strictly feasible at $F=0$, where both moment matrices
are $I/2$. Strong duality therefore gives an optimal pair $Z_+,Z_-$
with $U=\mathcal B((Z_++Z_-)/2)$ satisfying $\mu(U)\le2\delta$.
\end{proof}

\subsection{Exact normalization and simultaneous sandwiching}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For the designated sign pattern $\omega_0$, set
\[
     p_\omega=z_\omega^2-\mathbf{1}_{\{\omega=\omega_0\}}R,\qquad
     W=2(U+V).
\]
This ensures $\sum_\omega p_\omega=1$ and leaves all other entries
as squares. Before the correction, the incorrect patterns contribute
$H$ to the $\ell_1$ error, and the correct entry is $1+R-H$.
The correction adds at most $|R|$ to the error, so
Lemma~\ref{cert:gram} gives
\[
       \sum_{\omega\in\Omega}|p_\omega-e_\omega|
           \le H+|R-H|+|R|\le W,\qquad \mu(W)\le6\delta.
\]

For any test function $f\colon\Omega\to[0,1]$, put
$p_f=\sum_\omega f(\omega)p_\omega$. Since the coordinate errors sum
to zero, their positive and negative parts have equal mass, at most
$W/2$ each. Hence $|p_f-f(\sigma)|\le W/2$ simultaneously for all $f$.
Moreover,
\[
 p_f+W/2
     =\sum_\omega f(\omega)z_\omega^2+
                 \big(U-f(\omega_0)R\big)+V\ \in\ \Sigma_k,
\]
because $U-f(\omega_0)R$ is a convex combination of $U-R$ and $U$.
Replacing $f$ by $1-f$ gives $1-p_f+W/2\in\Sigma_k$ by normalization.

When $6\delta>2$, we can instead put $p_{\omega_0}=1$, all other
entries zero and $W=2$. The $\ell_1$ error is then at most two,
and the two upper polynomials are the nonnegative constants
$1+f(\omega_0)$ and $2-f(\omega_0)$. Thus in either case
$\mu(W)\le\min\{2,6\delta\}$, which gives the claimed bound after
enlarging the absolute constant.

Finally, for every positive measure $\lambda$ square-dominated
through $k$, the upper polynomial belongs to $\Sigma_k$, so
\begin{equation}\label{cert:transfer}
   \lambda(f(\sigma))\le \lambda(p_f+W/2)
     \le \mu(p_f+W/2)\le\mu(f(\sigma))+\mu(W).
\end{equation}
\end{proof}

\paragraph{Probability and subprobability measures.}
Taking $q=1$ in the square bound gives $\lambda(1)\le1$.
For a probability measure, square domination through $k$ is
equivalent to $2k$-wise uniformity. Indeed, the matrix
$I-\lambda(bb^\top)$ is positive semidefinite and every diagonal
entry is $1-\lambda(1)=0$, since $\chi_L^2=1$. The matrix therefore
vanishes, giving agreement with $\mu$ on every product of two Walsh
characters of degree at most $k$, hence on $\mathcal P_{2k}$.
This space contains the indicators of all assignments to at most
$2k$ bits. Conversely, $2k$-wise uniformity gives agreement on
$\mathcal P_{2k}$ by linearity, in particular on all such squares.

For a subprobability measure of mass less than one,
\eqref{cert:transfer} applies even when no positive measure can be
added to $\lambda$ to match the moments of $\mu$ through degree $2k$.
For example, take $k=1$, $n=3$ and $S=x_1x_2+x_2x_3+x_3x_1$.
The measure $d\lambda=(1/2+S/4)\,d\mu$ is positive and has mass
$1/2$, since $S$ takes values $-1,3$ and $\mu(S)=0$.
For every affine polynomial $q=a+\sum_i b_i x_i$,
\[
      (\mu-\lambda)(q^2)=\tfrac12a^2+
                    \tfrac14\sum_{i<j}(b_i-b_j)^2\ge0.
\]
Yet the nonnegative quadratic $1+S$ satisfies
$\lambda(1+S)=5/4>\mu(1+S)=1$. Adding a positive measure to
$\lambda$ can only increase the left-hand side.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:tv}]
For $K\ge2$, take $k=\lfloor K/2\rfloor$. A $K$-wise uniform law
$\nu$ agrees with $\mu$ on $\mathcal P_{2k}$, so we may apply
\eqref{cert:transfer} to $\mathbf{1}_B$ and $\mathbf{1}_{\Omega\setminus B}$
for any event $B\subseteq\Omega$. Since $\nu(1)=\mu(1)=1$, this gives
\[
    |\nu(\sigma\in B)-\mu(\sigma\in B)|\le\mu(W).
\]
Taking the supremum over $B$ and using $k\ge K/3$ gives the result
after adjusting the absolute constant. For $K=1$, the trivial bound
of one suffices.
\end{proof}

\section{Parallel cuts and the matching lower bound}\label{sec:lower}

Cao and Xiao~\cite[Section~6]{CX} use parallel halfspaces to
distinguish a parity constraint from full independence. We write
the test in terms of the product of the halfspace signs. Grouping up
to $d$ affine factors into one polynomial preserves this product,
so $M$ polynomials suffice to test the parity of up to $dM$ cuts.

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:tv}]
Take $n=K+1$, write $h(x)=\sum_{i=1}^n(1+x_i)/2$ for the number
of positive bits, and let $\nu$ be $\mu$ conditioned on $h$ being
even. Every assignment of at most $K$ bits has equally many
completions of each parity, so $\nu$ is $K$-wise uniform.
Since $d\nu/d\mu=1+(-1)^h$, every test function $g$ of $h$
satisfies $\nu(g)-\mu(g)=\mu\big((-1)^h g\big)$.

To make the contributions of successive cuts add with the same sign,
take $J$ to consist of the $r=\min\{dM,\lfloor\sqrt K\rfloor\}$
consecutive integers in $\{0,\ldots,K\}$ closest to $K/2$, breaking
a tie at the endpoints arbitrarily.
Partition $J$ into $M$ sets $J_i$ of size at most $d$, allowing empty
sets, and define
\[
       P_i(x)=\prod_{j\in J_i}\big(h(x)-j-\tfrac12\big).
\]
These polynomials have degree at most $d$ and never vanish on
the Boolean cube because $h$ is integer-valued. Take the indicator
\[
    g(h(x))=\mathbf{1}_{\{\prod_{i=1}^M\sgn P_i(x)>0\}}.
\]
Exactly one factor changes sign between levels $j$ and $j+1$ for
$j\in J$, and no factor changes sign for $j\notin J$. Thus
$g(j)-g(j+1)$ alternates between $1$ and $-1$ on $J$ and vanishes
elsewhere. Pascal's identity gives
\[
   \sum_{i=0}^j(-1)^i\binom ni=(-1)^j\binom{n-1}{j}.
\]
Summation by parts pairs these alternating differences with the
alternating partial sums, giving
\begin{align*}
 |\nu(g)-\mu(g)|
   &=2^{-n}\left|\sum_{i=0}^n g(i)(-1)^i\binom ni\right|\\
   &=2^{-n}\left|\sum_{j=0}^{K}
          (g(j)-g(j+1))(-1)^j\binom Kj\right|\\
   &= 2^{-n}\sum_{j\in J}\binom Kj .
\end{align*}
For $Y\sim\mathrm{Bin}(K,1/2)$ the last expression is
$\Pr[Y\in J]/2$. By Chebyshev's inequality, the interval
$|Y-K/2|\le\sqrt K$ contains at least $3/4$ of the mass on at
most $2\sqrt K+1$ integers. Since $J$ lies in this interval and
contains its $r$ largest point masses by symmetry and unimodality,
their average is at least the average over the interval. Consequently,
\[
   |\nu(g)-\mu(g)|\ge \frac{3r}{8(2\sqrt K+1)}
     \ge \frac1{16}\min\left\{1,\frac{dM}{\sqrt K}\right\},
\]
where we used $\lfloor\sqrt K\rfloor\ge\sqrt K/2$.
\end{proof}

\paragraph{Homogeneous quadratic forms.}
For $d=2$, one extra bit gives the same discrepancy for homogeneous
quadratic forms. Adjoin an independent uniform sign $t$ and map
$X$ to $(t,tX)$. If $X\sim\nu$, every set of at most $K$ coordinates
of $tX$ is uniform conditional on $t$, so the resulting law on $K+2$
bits is $K$-wise uniform. If $X\sim\mu$, the new input is fully
uniform. Homogenizing $P_i$ gives a quadratic form
$Q_i(t,y)=t^2P_i(y/t)$ with $Q_i(t,tX)=P_i(X)$ under both laws.

\begin{proof}[Proof of Corollary~\ref{cor:certificate-lower}]
Take $K=2k$ in the construction above and let $f$ be the test
function with $g=f(\sigma)$. For any polynomial vector in the
corollary, normalization and the pointwise $\ell_1$ bound give
$|p_f-g|\le W/2$. Since both $p_f$ and $W$ have degree at most
$2k$, their expectations agree under $\mu$ and $\nu$. Hence
\[
  \mu(W)=\frac{\nu(W)+\mu(W)}2
      \ge |\nu(g)-\mu(g)|
      \ge \frac1{16}\min\left\{1,\frac{dM}{\sqrt{2k}}\right\}.\qedhere
\]
\end{proof}

\section{Distance to the unit interval}\label{sec:interval}

In their work on invariance principles over codes, Barak et al.~\cite[Section~5.3]{BGHMRS}
asked whether a polynomial close to $[0,1]$ under bounded independence
must remain close on the uniform cube.
We give a quantitative transfer using only equality of second moments
and the discrepancy of the scalar thresholds.

Write $\zeta(t)=\operatorname{dist}(t,[0,1])^2$. For two probability
laws $\alpha,\beta$ on the line put
\[
       \Delta(\alpha,\beta)
       =\sup_{t\in\R}|\alpha((t,\infty))-\beta((t,\infty))|.
\]

\begin{lemma}\label{lem:interval}
If $\alpha$ and $\beta$ have the same finite second moment, then
\[
 \left|\sqrt{\alpha(\zeta)}-\sqrt{\beta(\zeta)}\right|
           \le\sqrt{\Delta(\alpha,\beta)} .
\]
\end{lemma}

\begin{proof}
Subtract the quadratic term~\cite[proof of Theorem~A.1]{KM}. The function
\[
  r(t)=t^2-\zeta(t)=
  \begin{cases}
       0 & t<0,\\
       t^2 & 0\le t\le1,\\
       2t-1 & t>1
  \end{cases}
\]
is nondecreasing. For $\tau>0$ put $L=1+1/\tau$ and $r_L=\min(r,L)$.
Integrating the probabilities of the upper level sets of $r_L$ gives
$|(\beta-\alpha)(r_L)|\le L\Delta(\alpha,\beta)$. Moreover
$0\le r-r_L\le\tau\zeta$, since $2u\le\tau u^2+1/\tau$ for
$u=t-1>0$. Equality of the second moments now yields
\[
 \alpha(\zeta)=\beta(\zeta)+(\beta-\alpha)(r)
       \le (1+\tau)\beta(\zeta)+(1+1/\tau)\Delta(\alpha,\beta).
\]
Taking the infimum over $\tau>0$ gives
$\sqrt{\alpha(\zeta)}\le\sqrt{\beta(\zeta)}+\sqrt{\Delta(\alpha,\beta)}$.
Interchange the two laws to conclude.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:interval}]
The two laws of $P$ have equal second moments since $\deg P^2\le K$.
Each test $P>t$ is a single polynomial threshold, so Lemma~\ref{lem:interval}
gives the first bound. For the second, once the absolute base $C$ is
large enough we have $K\ge2d$ and Theorem~\ref{thm:tv} yields
$\mathcal D_d(1,K)\le\varepsilon/4$.
\end{proof}

This proves Conjecture~5.14 of~\cite{BGHMRS} with
$\eta(\varepsilon)=\varepsilon/4$.
The implication holds for polynomials of arbitrary second moment.

\section{Thresholds of Gaussian coordinates}\label{sec:gaussian}

O'Donnell~\cite[p.~9]{Open} asks how much independence suffices for
one Gaussian polynomial threshold. We transfer the pointwise
certificate of Theorem~\ref{thm:main} to Euclidean sums of squares,
giving a unified bound for exact and approximate Gaussian moment
matching.

\subsection{Moment matching and a Euclidean certificate}

Let $\gamma$ be standard Gaussian measure on $\R^n$, and let
$\Sigma_k(\R^n)$ be the cone of finite sums of squares
of real polynomials on $\R^n$ of total degree at most $k$.

\begin{theorem}[Gaussian thresholds from bounded moments]\label{thm:gaussian-moments}
There is an absolute constant $C>0$ such that for all integers
$n,d,M,K\ge1$, every probability law $\nu$ on $\R^n$ whose mixed
moments through total degree $K$ exist and match those of standard
Gaussian measure $\gamma$, and all real polynomials $P_1,\ldots,P_M$ on
$\R^n$ of total degree at most $d$,
\[
 d_{\TV}(\sigma_\#\nu,\sigma_\#\gamma)
 \le \min\left\{1,\frac{C^d M}{\sqrt K}\right\}.
\]
\end{theorem}

We deduce this from a Euclidean counterpart of Theorem~\ref{thm:main}.

\begin{theorem}[Euclidean sum-of-squares certificate]\label{thm:gaussian-certificate}
For all integers
$n,d,M,k\ge1$, real polynomials $P_1,\ldots,P_M$ on $\R^n$ of degree
at most $d$, and any $\omega_0\in\Omega$, there exist polynomials
$p_\omega$ on $\R^n$ of degree at most $2k$ ($\omega\in\Omega$) and
$W\in\Sigma_k(\R^n)$ with $\sum_\omega p_\omega=1$ on $\R^n$ such that
every $p_\omega$ ($\omega\ne\omega_0$) is the square of a
degree-at-most-$k$ polynomial. At every $x\in\R^n$,
\[
 \sum_{\omega\in\Omega}
   |p_\omega(x)-\mathbf{1}_{\{\sigma(x)=\omega\}}|
 \le W(x),
 \qquad
 \gamma(W)\le\min\left\{2,\frac{C^d M}{\sqrt k}\right\}.
\]
For every $B\subseteq\Omega$, $p_B=\sum_{\omega\in B}p_\omega$ satisfies
$|p_B(x)-\mathbf{1}_{\{\sigma(x)\in B\}}|\le W(x)/2$ on $\R^n$, and
$p_B+W/2,1-p_B+W/2\in\Sigma_k(\R^n)$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:gaussian-moments}]
For $K=1$ the bound is $1$ once $C\ge1$. For $K\ge2$ set
$k=\lfloor K/2\rfloor\ge K/3$ and apply
Theorem~\ref{thm:gaussian-certificate}. For any $B\subseteq\Omega$,
$p_B$ and $W$ have degree at most $2k\le K$, so
$\nu(p_B+W/2)=\gamma(p_B+W/2)$. Sandwiching yields
$\nu(\sigma\in B)\le\nu(p_B+W/2)=\gamma(p_B+W/2)\le
\gamma(\sigma\in B)+\gamma(W)$. Applying this to $\Omega\setminus B$
gives $|\nu(\sigma\in B)-\gamma(\sigma\in B)|\le\gamma(W)\le
C^d M/\sqrt K$ after increasing $C$.
\end{proof}

To prove Theorem~\ref{thm:gaussian-certificate}, fix $n,k\ge1$. For
$m\ge2k$, partition $I_m=\bigcup_{r=1}^n I_{m,r}$ with
$I_{m,r}=\{r\}\times\{1,\ldots,m\}$, let $\mu_m$ be uniform on
$\{-1,1\}^{I_m}$, and write $\Sigma_k(\{-1,1\}^{I_m})$ for its Boolean
sum-of-squares cone modulo $x_e^2=1$. Put
$S_r(x)=m^{-1/2}\sum_{e\in I_{m,r}}x_e$ and $S=(S_1,\ldots,S_n)$,
mapping $\{-1,1\}^{I_m}$ onto $\mathcal G_m^n$, where
$\mathcal G_m=\{(-m+2a)/\sqrt m\mid a\in\mathbb{Z},\ 0\le a\le m\}$. Let
$h_0,h_1,\ldots$ be the normalized probabilists' Hermite polynomials
($h_0(t)=1$, $h_1(t)=t$,
$t\,h_j(t)=\sqrt{j+1}\,h_{j+1}(t)+\sqrt j\,h_{j-1}(t)$ for $j\ge1$). On
any finite $J$, $h_\alpha(y)=\prod_{e\in J}h_{\alpha_e}(y_e)$
($\alpha\in\mathbb{Z}_{\ge0}^J$) is an orthonormal $L^2$-basis for
standard Gaussian measure on $\R^J$.

\begin{lemma}[Passage of sums of squares]\label{lem:gaussian-sos}
Fix integers $n,k\ge1$.
\begin{enumerate}
\item[(a)] For $m\ge2k$, $0\le D\le2k$, and multilinear $F$ on
$\{-1,1\}^{I_m}$ of degree at most $D$, there is a unique polynomial
$B$ on $\R^n$ of total degree at most $D$ with
$B(s)=\E_{\mu_m}[F(X)\mid S(X)=s]$ on $\mathcal G_m^n$.
\item[(b)] If $F_m\in\Sigma_k(\{-1,1\}^{I_m})$ satisfies
$\mu_m(F_m)\le L$ for all $m\ge2k$ and $B_m$ is the degree-at-most-$2k$
polynomial matching $\E_{\mu_m}[F_m(X)\mid S(X)=s]$ on $\mathcal G_m^n$, then
there exist $G_m\in\Sigma_k(\R^n)$ with $\gamma(G_m)=\mu_m(F_m)$ and
$B_m-G_m\to0$ coefficientwise. Hence $(B_m)$ has bounded coefficients,
and any limit point $B$ lies in $\Sigma_k(\R^n)$ with
$\gamma(B)=\lim_{j\to\infty}\mu_{m_j}(F_{m_j})$ along $B_{m_j}\to B$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), take $F=\chi_A$ ($|A|\le D$) by linearity, and set
$A_i=A\cap I_{m,i}$, $\ell_i=|A_i|$. Given $S(X)=s\in \mathcal G_m^n$, the blocks
are independent, and block $i$ is uniform over $x^{(i)}\in\{-1,1\}^m$
with $a_i=(m+\sqrt m\,s_i)/2$ entries equal to $1$. By symmetry,
$\E_{\mu_m}[\prod_{e\in A_i}X_e\mid S_i(X)=s_i]$ is
$\binom{m}{\ell_i}^{-1}$ times the $u^{\ell_i}$-coefficient of
$\prod_{r=1}^m(1+x_r^{(i)}u)=(1+u)^{a_i}(1-u)^{m-a_i}$, namely
$\binom{m}{\ell_i}^{-1}\sum_{r=0}^{\ell_i}(-1)^{\ell_i-r}
\binom{a_i}{r}\binom{m-a_i}{\ell_i-r}$. Since $\binom{t}{r}$ is a
degree-$r$ polynomial vanishing on $\{0,\ldots,r-1\}$ and $a_i$ is
affine in $s_i$, this holds for all $a_i\in\{0,\ldots,m\}$ and has
degree at most $\ell_i$ in $s_i$. Multiplying over $i$ gives total
degree at most $|A|\le D$. Uniqueness follows by induction on $n$ after
expanding in $s_n$, as $D\le m<|\mathcal G_m|$.

For~(b), write $F_m=\sum_u f_{m,u}^2$ on $\{-1,1\}^{I_m}$ with
multilinear $f_{m,u}$ of degree at most $k$. Reducing $x_e^2=1$ gives
degree at most $2k$, defining $B_m$ by~(a). Let $Z\sim\gamma_{nm}$ on
$\R^{I_m}$, so $S(Z)\sim\gamma$, and put $Y_e=Z_e-m^{-1/2}S_i(Z)$ for
$e\in I_{m,i}$. Since $\E[Y_e S_j(Z)]=0$, $Y$ is independent of $S(Z)$.
With $\wt s_e=s_i$ for $e\in I_{m,i}$, $Z=Y+m^{-1/2}\wt{S(Z)}$. Put
$G_m(s)=\E_Y[\sum_u f_{m,u}(Y+m^{-1/2}\wt s)^2]
=\E_{\gamma_{nm}}[\sum_u f_{m,u}(Z)^2\mid S(Z)=s]$. Let
$h(s)=(h_\beta(s))_{|\beta|\le k}$. Expanding
$f_{m,u}(Y+m^{-1/2}\wt s)=a_{m,u}(Y)^\top h(s)$ (with polynomial
entries in $Y$) gives $G_m(s)=h(s)^\top M_m h(s)$ with
$M_m=\sum_u\E_Y[a_{m,u}(Y)a_{m,u}(Y)^\top]\succeq0$, so
$G_m\in\Sigma_k(\R^n)$. Hermite orthonormality, independence of $Y$ and
$S(Z)$, and orthonormality of squarefree monomials under $\gamma_{nm}$
and $\mu_m$ yield
$\tr M_m=\gamma(G_m)=\sum_u\E_{\gamma_{nm}}[f_{m,u}(Z)^2]
=\mu_m(F_m)\le L$. Since $M_m\succeq0$, every entry lies in $[-L,L]$, so
the coefficients of $G_m$ are uniformly bounded.

Let $\mathbf{1}_A,e_j\in\{0,1\}^{I_m}$ be indicators, so
$h_{\mathbf{1}_A}=\chi_A$. Let $\Pi$ be the orthogonal projection in
$L^2(\gamma_{nm})$ onto
$\mathcal H_{\mathrm{sf}}=\operatorname{span}\{h_{\mathbf{1}_A}\mid
A\subseteq I_m\}$, identifying $L^2(\mu_m)$ unitarily with
$\mathcal H_{\mathrm{sf}}$ via $\chi_A\mapsto h_{\mathbf{1}_A}$, and
let $T_i$ be multiplication by $S_i(Z)$ on polynomials. By the Hermite
recurrence,
\[
 T_i h_{\mathbf{1}_A}
 =\frac{1}{\sqrt m}\sum_{j\in I_{m,i}}h_{\mathbf{1}_{A\triangle\{j\}}}
  +\sqrt{\frac{2}{m}}\sum_{j\in A\cap I_{m,i}}h_{\mathbf{1}_A+e_j}.
\]
The first sum lies in $\mathcal H_{\mathrm{sf}}$ and represents
multiplication by $S_i(X)$ on $L^2(\mu_m)$. The second lies in
$\mathcal H_{\mathrm{sf}}^\perp$ with orthonormal terms, since distinct
$(A,j)$ give distinct $\mathbf{1}_A+e_j$ (unique entry $2$ at $j$). For
$D\ge0$, let $V_{\le D}\subset L^2(\gamma_{nm})$ be the space of
polynomials of degree at most $D$. Any
$g=\sum_{|A|\le D}c_A h_{\mathbf{1}_A}\in\mathcal H_{\mathrm{sf}}\cap
V_{\le D}$ satisfies
$\|(I-\Pi)T_i g\|^2=(2/m)\sum_{|A|\le D}|A\cap I_{m,i}|c_A^2
\le(2D/m)\|g\|^2$. Since $\Pi$ preserves $V_{\le D}$ and
$T_i(V_{\le D})\subseteq V_{\le D+1}$, self-adjointness of $T_i$ and
$\Pi$ gives
\[
 \|(I-\Pi)T_i\Pi|_{V_{\le D}}\|_{\op}\le\sqrt{2D/m},
 \qquad
 \|\Pi T_i(I-\Pi)|_{V_{\le D}}\|_{\op}\le\sqrt{2(D+1)/m}.
\]
By rotational invariance of $\gamma_{nm}$, $T_i|_{V_{\le D}}$ is
unitarily equivalent to multiplication by a single standard Gaussian
coordinate $w$; in the rotated Hermite basis, the Hermite recurrence
splits multiplication by $w$ into raising and lowering shifts of
weights at most $\sqrt{D+1}$ and $\sqrt D$, so
$\|T_i|_{V_{\le D}}\|_{\op}\le2\sqrt{D+1}$.

Fix $|\alpha|=r\le2k$ with $S^\alpha=S_{i_1}\cdots S_{i_r}$ and
$f=f_{m,u}\in\mathcal H_{\mathrm{sf}}\cap V_{\le k}$. Then
$\E_{\gamma_{nm}}[S(Z)^\alpha f(Z)^2]
=\langle f,\Pi T_{i_1}\cdots T_{i_r}\Pi f\rangle$ and
$\E_{\mu_m}[S(X)^\alpha f(X)^2]
=\langle f,\Pi T_{i_1}\Pi\cdots\Pi T_{i_r}\Pi f\rangle$, matching for
$r\le1$. For $r\ge2$, insert $I=\Pi+(I-\Pi)$ between adjacent $T_{i_q}$.
With $P_0=\Pi$, $P_1=I-\Pi$, and $\varepsilon_0=\varepsilon_r=0$, the
all-zero string cancels the Boolean expectation, leaving
$\sum_{\varepsilon\in\{0,1\}^{r-1}\setminus\{0\}}
\langle f,P_{\varepsilon_0}T_{i_1}P_{\varepsilon_1}\cdots
T_{i_r}P_{\varepsilon_r}f\rangle$. Intermediate vectors stay in
$V_{\le 3k}$. For nonzero $\varepsilon$, put
$b=\min\{q\mid\varepsilon_q=1\}$ and $a=\max\{q\mid\varepsilon_q=1\}$,
so $1\le b<a+1\le r$. By idempotence of $\Pi$ and $I-\Pi$, factors $b$
and $a+1$ are $\Pi T_{i_b}(I-\Pi)$ and $(I-\Pi)T_{i_{a+1}}\Pi$, each of
norm $\lesssim\sqrt{k/m}$ on $V_{\le 3k}$, while the other $r-2$
factors have norm $\lesssim\sqrt k$. Summing over the $2^{r-1}-1$
nonzero strings and over $u$ with $\sum_u\|f_{m,u}\|^2=\mu_m(F_m)\le L$
and conditioning yields
$|\E_\gamma[S^\alpha G_m(S)]-\E_{\mu_m}[S(X)^\alpha B_m(S(X))]|
\le(Ck)^k L/m\to0$.

Write $B_m=b_m^\top\psi_{2k}$, $G_m=g_m^\top\psi_{2k}$ for
$\psi_{2k}(s)=(s^\alpha)_{|\alpha|\le 2k}$,
$\Gamma_m=\E_{\mu_m}[\psi_{2k}(S(X))\psi_{2k}(S(X))^\top]$, and
$\Gamma=\E_\gamma[\psi_{2k}(S)\psi_{2k}(S)^\top]$. By block
independence, $\Gamma_m\to\Gamma$ reduces to
$\E_{\mu_m}[S_1(X)^p]\to\E_\gamma[S_1^p]$ ($0\le p\le 4k$). Odd $p$
vanish by symmetry. For $p=2\ell\ge2$, expanding
$m^{-\ell}(\sum_{r=1}^m X_{1,r})^{2\ell}$ gives
$(2\ell-1)!!\prod_{j=0}^{\ell-1}(1-j/m)+O_\ell(1/m)\to(2\ell-1)!!$,
splitting paired distinct indices from tuples with fewer than $\ell$
distinct indices. Positive density of $\gamma$ gives $\Gamma\succ0$, so
$\Gamma_m^{-1}\to\Gamma^{-1}$. From $\Gamma_m b_m-\Gamma g_m\to0$ and
boundedness of $(g_m)$,
$\Gamma_m(b_m-g_m)=(\Gamma_m b_m-\Gamma g_m)+(\Gamma-\Gamma_m)g_m\to0$,
so $b_m-g_m\to0$. Thus $B_m-G_m\to0$ coefficientwise and $(b_m)$ is
bounded. Along $B_{m_j}\to B$, also $G_{m_j}\to B$, and a further
subsequence with $M_{m_j}\to M\succeq0$ (as $\tr M_{m_j}\le L$) gives
$B=h^\top M h\in\Sigma_k(\R^n)$. Moment convergence through degree $2k$
yields $\gamma(B)=\lim_{j\to\infty}\E_{\mu_{m_j}}[B_{m_j}(S(X))]
=\lim_{j\to\infty}\mu_{m_j}(F_{m_j})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gaussian-certificate}]
For $m\ge2k$, pick
$t_m\in(m^{-1/4},2m^{-1/4})$ with $t_m\ne|P_i(s)|$ for all
$1\le i\le M$ and $s\in\mathcal G_m^n$. For $i=1,\ldots,M$, list
$P_i(S(X))-t_m$ followed by $P_i(S(X))+t_m$. These $2M$ polynomials on
$\{-1,1\}^{I_m}$ have degree at most $d$ and never vanish. Set
$\wt\Omega=\{-1,0,1\}^{2M}$ and define $\iota\colon\Omega\to\wt\Omega$
coordinatewise by
\[
 -1\mapsto(-1,-1),\qquad 0\mapsto(-1,1),\qquad 1\mapsto(1,1).
\]
Put $\sigma_i^{(m)}(s)=-1,0,1$ according as $P_i(s)<-t_m$,
$|P_i(s)|<t_m$, or $P_i(s)>t_m$. The joint sign vector
$\wt\sigma^{(m)}(X)$ of these $2M$ polynomials equals
$\iota(\sigma^{(m)}(S(X)))$, so no $\tau\notin\iota(\Omega)$ occurs.

Apply Section~\ref{sec:certificates} on $\{-1,1\}^{I_m}$ to these $2M$
polynomials with designated pattern $\wt\omega_0=\iota(\omega_0)$,
yielding $\wt p_\tau^{(m)}$ and $W^{(m)}\in\Sigma_k(\{-1,1\}^{I_m})$
with $\mu_m(W^{(m)})\le\min\{2,C^d M/\sqrt k\}$ (absorbing the factor
$2$ into $C^d$). In the main branch,
$\wt p_\tau^{(m)}=(z_\tau^{(m)})^2$ ($\tau\ne\wt\omega_0$) with
$z_\tau^{(m)}=Ae_\tau^{(m)}$ and
$e_\tau^{(m)}=\mathbf{1}_{\{\wt\sigma^{(m)}=\tau\}}$. Unused
$\tau\notin\iota(\Omega)$ have $e_\tau^{(m)}=0$, hence
$\wt p_\tau^{(m)}=0$. Each $e_{\iota(\omega)}^{(m)}$ depends only on
$S(X)$, so it is invariant under block permutations within each
$I_{m,r}$. Because the radial Walsh multiplier $A$ commutes with
coordinate permutations, $z_{\iota(\omega)}^{(m)}$ is block-permutation
invariant of degree at most $k$, hence constant on fibers $\{S(X)=s\}$.
Lemma~\ref{lem:gaussian-sos}(a) ($D=k$) gives
$z_{\iota(\omega)}^{(m)}(X)=q_\omega^{(m)}(S(X))$ for a unique
degree-at-most-$k$ polynomial $q_\omega^{(m)}$ on $\R^n$. In the
fallback branch ($\wt p_{\wt\omega_0}^{(m)}=1$, other
$\wt p_\tau^{(m)}=0$, $W^{(m)}=2$), unused codes vanish and
$q_\omega^{(m)}=0$ ($\omega\ne\omega_0$). Putting
$p_\omega^{(m)}=\wt p_{\iota(\omega)}^{(m)}$ and dropping zero entries
preserves $\sum_\omega p_\omega^{(m)}=1$,
$p_\omega^{(m)}(X)=q_\omega^{(m)}(S(X))^2$ ($\omega\ne\omega_0$), and
the bounds of Theorem~\ref{thm:main} for $\sigma^{(m)}(S(X))$.

For any polynomial $F$ on $\{-1,1\}^{I_m}$ of degree at most $2k$,
Lemma~\ref{lem:gaussian-sos}(a) gives a unique polynomial on $\R^n$ of
degree at most $2k$ matching $\E_{\mu_m}[F(X)\mid S(X)=s]$ on
$\mathcal G_m^n$. Let $\overline W^{(m)}$ and $\overline p_\omega^{(m)}$
be the resulting polynomials for $W^{(m)}$ and $p_\omega^{(m)}$, and put
$p_B^{(m)}=\sum_{\omega\in B}p_\omega^{(m)}$ and
$\overline p_B^{(m)}=\sum_{\omega\in B}\overline p_\omega^{(m)}$ for
$B\subseteq\Omega$. By uniqueness and linearity on $\mathcal G_m^n$,
$\overline p_\omega^{(m)}=(q_\omega^{(m)})^2$ for $\omega\ne\omega_0$,
$\sum_\omega\overline p_\omega^{(m)}=1$, and
$\overline p_B^{(m)}+\overline W^{(m)}/2$ is the corresponding
polynomial for $p_B^{(m)}+W^{(m)}/2$. Conditioning on $S(X)=s$ and
using convexity yields, for all $s\in\mathcal G_m^n$ and
$B\subseteq\Omega$,
\begin{align*}
 \sum_\omega
   \big|\overline p_\omega^{(m)}(s)-\mathbf{1}_{\{\sigma^{(m)}(s)=\omega\}}\big|
 &\le \overline W^{(m)}(s),\\
 \big|\overline p_B^{(m)}(s)-\mathbf{1}_{\{\sigma^{(m)}(s)\in B\}}\big|
 &\le \overline W^{(m)}(s)/2.
\end{align*}
Moreover $\mu_m(W^{(m)})\le2$,
$\mu_m(p_B^{(m)}+W^{(m)}/2)\le1+\mu_m(W^{(m)})\le3$, and
$\mu_m(p_\omega^{(m)})\le1+\mu_m(W^{(m)})/2\le2$ ($\omega\ne\omega_0$).
Since $W^{(m)},p_B^{(m)}+W^{(m)}/2\in\Sigma_k(\{-1,1\}^{I_m})$,
Lemma~\ref{lem:gaussian-sos}(b) bounds the coefficients of
$\overline W^{(m)}$ and $\overline p_B^{(m)}+\overline W^{(m)}/2$
uniformly. Writing $q_\omega^{(m)}=v_\omega^{(m)\top}\psi_k$ with
$\psi_k(s)=(s^\alpha)_{|\alpha|\le k}$, the Gram matrix
$\Gamma_m^{(k)}=\E_{\mu_m}[\psi_k(S(X))\psi_k(S(X))^\top]$ is a
principal submatrix of $\Gamma_m$, so
$\Gamma_m^{(k)}\to\Gamma^{(k)}=\E_\gamma[\psi_k(S)\psi_k(S)^\top]\succ0$.
With $\lambda_0>0$ the smallest eigenvalue of $\Gamma^{(k)}$,
$\Gamma_m^{(k)}\succeq(\lambda_0/2)I$ for large $m$, so
$(\lambda_0/2)\|v_\omega^{(m)}\|_2^2\le\mu_m(p_\omega^{(m)})\le2$,
bounding $(v_\omega^{(m)})$ uniformly.

Since $n,k,M$ are fixed, compactness gives a subsequence $(m_j)$ along
which $\overline W^{(m_j)}\to W$,
$q_\omega^{(m_j)}\to q_\omega$ ($\omega\ne\omega_0$), and
$\overline p_B^{(m_j)}+\overline W^{(m_j)}/2\to U_B$ ($B\subseteq\Omega$)
coefficientwise. Put $p_\omega=q_\omega^2$ ($\omega\ne\omega_0$) and
$p_{\omega_0}=1-\sum_{\omega\ne\omega_0}p_\omega$. Then
$\sum_\omega p_\omega=1$, $\overline p_\omega^{(m_j)}\to p_\omega$ for
all $\omega$, and $U_B=p_B+W/2$. Lemma~\ref{lem:gaussian-sos}(b) gives
$W,p_B+W/2,1-p_B+W/2\in\Sigma_k(\R^n)$ (via $\Omega\setminus B$) and
$\gamma(W)=\lim_{j\to\infty}\mu_{m_j}(W^{(m_j)})\le\min\{2,C^d M/\sqrt k\}$.

Fix $x\in\R^n$. For $m\ge\max\{1,\max_r x_r^2\}$, each
$x_r\in[-\sqrt m,\sqrt m]$ and $\mathcal G_m$ has spacing $2/\sqrt m$, so a
nearest $s^{(m)}\in \mathcal G_m^n$ satisfies $\|s^{(m)}-x\|_2\le\sqrt{n/m}$.
Since each $P_i$ is Lipschitz on $\{y\mid\|y-x\|_2\le\sqrt n\}$, some
$L_x>0$ gives $|P_i(s^{(m)})-P_i(x)|\le L_x\sqrt n\,m^{-1/2}$ for all
$i$. With $t_m\in(m^{-1/4},2m^{-1/4})$, $P_i(x)=0$ implies
$|P_i(s^{(m)})|<t_m$ for large $m$, while $P_i(x)\ne0$ implies
$P_i(s^{(m)})\to P_i(x)$ and $t_m\to0$. Hence
$\sigma^{(m)}(s^{(m)})=\sigma(x)$ for all large $m$. Evaluating the
grid inequalities at $s^{(m_j)}$ and letting $j\to\infty$ proves both
pointwise bounds at $x$.
\end{proof}

Since the upper polynomials in Theorem~\ref{thm:gaussian-certificate}
are sums of squares, moment matching relaxes to a one-sided Hermite
bound.

\begin{corollary}[Approximate moment matching]\label{cor:gaussian-robust}
Let $n,d,M,k\ge1$, let $P_1,\ldots,P_M$ have degree at most $d$ on
$\R^n$, and let
$h(x)=(h_\alpha(x))_{|\alpha|\le k}$ be the column of normalized
Hermite polynomials of degree at most $k$. If a probability law $\nu$
on $\R^n$ has finite moments through degree $2k$ satisfying
$\E_{X\sim\nu}[h(X)h(X)^\top]\preceq(1+\tau)I$ ($\tau\ge0$), then
\[
 d_{\TV}(\sigma_\#\nu,\sigma_\#\gamma)
 \le \min\left\{1,\frac{C^d M}{\sqrt k}+\tau\right\}.
\]
If $|\nu(x^\alpha)-\gamma(x^\alpha)|\le\eta$ for all $|\alpha|\le 2k$,
then $\tau=2^k\binom{n+k}{k}\eta$ suffices.
\end{corollary}

\begin{proof}
Any $Q\in\Sigma_k(\R^n)$ writes as $Q(x)=h(x)^\top Z h(x)$ with
$Z\succeq0$ and $\gamma(Q)=\tr Z$, so
$\nu(Q)=\tr(Z\E_\nu[h(X)h(X)^\top])\le(1+\tau)\gamma(Q)$. Take $W$ and
$p_\omega$ from Theorem~\ref{thm:gaussian-certificate}, so
$W\in\Sigma_k(\R^n)$ and $\gamma(W)\le C^d M/\sqrt k$. For each
$B\subseteq\Omega$, the upper polynomial $U_B=p_B+W/2$ lies in
$\Sigma_k(\R^n)$ and satisfies
$\mathbf{1}_{\{\sigma\in B\}}\le U_B\le\mathbf{1}_{\{\sigma\in B\}}+W$,
giving $\gamma(U_B)\le\gamma(\sigma\in B)+\gamma(W)$. Since
$\nu(\sigma\in B)\le\min\{1,\nu(U_B)\}$ and
$\min\{1,(1+\tau)x\}\le x+\tau$ for $x,\tau\ge0$,
\[
 \nu(\sigma\in B)
 \le \min\big\{1,\,(1+\tau)\gamma(U_B)\big\}
 \le \gamma(U_B)+\tau
 \le \gamma(\sigma\in B)+\gamma(W)+\tau.
\]
Taking the supremum over $B\subseteq\Omega$ gives
$d_{\TV}(\sigma_\#\nu,\sigma_\#\gamma)\le\gamma(W)+\tau
\le C^d M/\sqrt k+\tau$, and combining with $d_{\TV}\le1$ proves the
first claim.

Write $\|Q\|_{\ell_1}$ for the sum of absolute monomial coefficients of
$Q$, which is submultiplicative and multiplicative across disjoint
variables. From $h_j(t)=j^{-1/2}t\,h_{j-1}(t)-\sqrt{1-1/j}\,h_{j-2}(t)$
and Cauchy--Schwarz, $\|h_j\|_{\ell_1}^2\le\|h_{j-1}\|_{\ell_1}^2+
\|h_{j-2}\|_{\ell_1}^2$ for $j\ge2$. Since
$\|h_0\|_{\ell_1}=\|h_1\|_{\ell_1}=1$, induction gives
$\|h_j\|_{\ell_1}\le2^{j/2}$ and hence
$\|h_\alpha h_\beta\|_{\ell_1}\le2^k$ for $|\alpha|,|\beta|\le k$.
Every entry of $E=\E_\nu[h(X)h(X)^\top]-I$ therefore has magnitude at
most $2^k\eta$. Since $E$ has size $N=\binom{n+k}{k}$,
$\|E\|_{\op}\le\|E\|_F\le2^k N\eta$, giving
$\E_\nu[h(X)h(X)^\top]\preceq(1+2^k N\eta)I$.
\end{proof}

Every monomial of degree at most $K$ depends on at most $K$
coordinates, so Theorem~\ref{thm:gaussian-moments} already applies to
any law agreeing with $\gamma$ on every $K$-coordinate marginal. In
that setting, a direct coupling with the Boolean cube bypasses the
sum-of-squares transfer and bounds the total variation directly by
$\mathcal D_d(2M,K)$.

\begin{corollary}\label{cor:gaussian}
Let $\gamma$ be standard Gaussian measure on $\R^n$. Suppose a
probability law $\nu$ agrees with $\gamma$ on every marginal of
at most $K$ coordinates, where $K\ge1$.
For the joint ternary signs $\sigma$ of $M$ real polynomials
$P_1,\ldots,P_M$ of degree at most $d\ge1$,
\[
 d_{\TV}(\sigma_\#\nu,\sigma_\#\gamma)
 \le \mathcal D_d(2M,K)\le \min\{1,C^dM/\sqrt K\}.
\]
\end{corollary}

\begin{proof}
Let $F_m$ be the distribution function of the sum of $m$ independent
fair signs divided by $\sqrt m$, and $\Phi$ the standard normal
distribution function. For $X$ of law $\nu$ or $\gamma$ put
$Y_i^{(m)}=F_m^{-1}(\Phi(X_i))$, using the left quantile.
Given $X$, draw independent blocks of $m$ signs, each uniform among
strings with normalized sum $Y_i^{(m)}$. Each block is uniform
unconditionally, since its sum has distribution function $F_m$.
Under $\nu$ any $K$ or fewer blocks are independent, so the bits
are $K$-wise uniform. Under $\gamma$ all bits are independent.
For every $x\in\R$ and $\varepsilon>0$, the central limit theorem gives
$F_m(x-\varepsilon)<\Phi(x)<F_m(x+\varepsilon)$ for all large $m$.
Thus $Y^{(m)}\to X$ almost surely.

The law $\nu$ may charge a zero set. Choose $t\downarrow0$ avoiding
the countably many atoms of all $|P_j(X)|$ under both laws.
For fixed such $t$ the labels
$\mathbf{1}_{\{P_j>t\}}-\mathbf{1}_{\{P_j<-t\}}$ at $Y^{(m)}$
are determined by the signs of $P_j(Y^{(m)})\pm t$.
These $2M$ polynomials have degree at most $d$ in the bits, so the joint
label laws differ in total variation by at most $\mathcal D_d(2M,K)$.
First let $m\to\infty$, then $t\downarrow0$. At each step the labels
converge almost surely, including at zeros in the second step.
Their alphabet is finite, so the bound passes to both limits.
Theorem~\ref{thm:tv} gives the last inequality after increasing $C$.
\end{proof}

\subsection{A matching Gaussian lower bound}

\begin{proposition}\label{prop:gaussian-lower}
For all integers $d,M,K\ge1$ and standard Gaussian measure $\gamma$ on
$\R^{2K}$, there exist a probability law $\nu$ on $\R^{2K}$ and real
polynomials $P_1,\ldots,P_M$ of degree at most $d$ such that $\nu$ has
density in $[1/2,3/2]$ relative to $\gamma$, matches $\gamma$ on
every marginal of at most $K$ coordinates, and satisfies
\[
 d_{\TV}(\sigma_\#\nu,\sigma_\#\gamma)
 \ge c\min\Bigl\{1,\frac{dM}{\sqrt K}\Bigr\}.
\]
\end{proposition}

\begin{proof}
Put $S(x)=\sum_{j=1}^{2K}x_j$, $a=e^{-8}$, and $\zeta(t)=e^{4it}-a$.
Split $e^{4iS(x)}=\prod_{j=1}^{2K}(a+\zeta(x_j))
=\sum_{T\subseteq[2K]}a^{2K-|T|}\prod_{j\in T}\zeta(x_j)=U(x)+R(x)$
into $|T|>K$ and $|T|\le K$, and set
$W=\operatorname{Im}U=\sin(4S)-\operatorname{Im}R$. Since
$|\zeta|\le1+a$ and $0<a<1+a$, each term of $R$ is at most
$[a(1+a)]^K$. Summing over at most $4^K$ subsets with
$4e^{-8}(1+e^{-8})<1/64$ gives $|R|\le64^{-K}$, so $|W|<3/2$ and
$1+\frac13 W\in[1/2,3/2]$. For $X\sim\gamma$,
$\E_\gamma[\zeta(X_j)]=e^{-8}-a=0$. For any $I\subseteq[2K]$ with
$|I|\le K$, every $T$ with $|T|>K$ meets $[2K]\setminus I$, so
independence and boundedness of $\zeta$ give
$\E_\gamma[\prod_{j\in T}\zeta(X_j)\mid X_I]=0$ and
$\E_\gamma[W(X)\mid X_I]=0$ almost surely. Taking $I=\varnothing$ shows
$d\nu=(1+\frac13 W)\,d\gamma$ is a probability law, and the tower
property gives equality on every marginal of at most $K$ coordinates.

Put $r=\min\{dM,\lfloor\sqrt K\rfloor\}$, $b_j=j\pi/4$ ($0\le j<r$),
$b_{-1}=-\infty$, $b_r=\infty$, and
$f(s)=(-1)^{r-1}\sgn\prod_{j=0}^{r-1}(s-b_j)$. Partition
$\{0,\ldots,r-1\}$ into $M$ sets $J_m$ of size at most $d$ and set
$P_m(x)=\prod_{j\in J_m}(S(x)-b_j)$ (empty products $1$). Then
$\deg P_m\le d$, $f(S)=(-1)^{r-1}\prod_{m=1}^M\sgn P_m$, and
$f=(-1)^k$ on $(b_k,b_{k+1})$ ($-1\le k<r$), so
$f(b_j^+)-f(b_j^-)=2(-1)^j$. Under $\gamma$, $S(X)\sim\mathcal{N}(0,2K)$
has density $g(s)=(4\pi K)^{-1/2}e^{-s^2/(4K)}$, with
$g'(s)=-(s/(2K))g(s)$ and $g''(s)=(s^2/(4K^2)-1/(2K))g(s)$. Integrating
by parts twice on each $(b_k,b_{k+1})$ gives boundary terms
$[-\frac14 g(s)\cos(4s)+\frac1{16}g'(s)\sin(4s)]_{b_k}^{b_{k+1}}$,
vanishing at $\pm\infty$. Since $\sin(4b_j)=0$ and $\cos(4b_j)=(-1)^j$,
summing $(-1)^k$ times these identities yields
\[
 \E_\gamma\big[f(S(X))\sin(4S(X))\big]
 =\frac12\sum_{j=0}^{r-1}g(b_j)
  -\frac1{16}\int_{-\infty}^\infty f(s)g''(s)\sin(4s)\,ds.
\]
For $0\le j<r$, $b_j<\pi\sqrt K/4$ gives
$g(b_j)>(4\pi K)^{-1/2}e^{-\pi^2/64}>1/(5\sqrt K)$. From
$\int s^2 g(s)\,ds=2K$ we get
$\int|g''(s)|\,ds\le\int(s^2/(4K^2)+1/(2K))g(s)\,ds=1/K$. Using
$|f|\le1$, $|R|\le64^{-K}\le1/(64\sqrt K)$ (as
$64^{K-1}\ge K\ge\sqrt K$), and $r,K\ge1$ yields
$\E_\gamma[f(S(X))W(X)]>r/(10\sqrt K)-1/(16K)-1/(64\sqrt K)
>r/(50\sqrt K)$. Put $A=\{z\in\Omega\mid(-1)^{r-1}\prod_{m=1}^M z_m=1\}$
and $E=\sigma^{-1}(A)=\{x\in\R^{2K}\mid f(S(x))=1\}$. Since $S(X)$ has
a continuous density, $\mathbf{1}_E(X)=\frac12(1+f(S(X)))$ almost
surely. Using $\E_\gamma[W(X)]=0$ and $r\ge\frac12\min\{dM,\sqrt K\}$,
$d_{\TV}(\sigma_\#\nu,\sigma_\#\gamma)\ge\nu(E)-\gamma(E)
=\frac16\E_\gamma[f(S(X))W(X)]>r/(300\sqrt K)
\ge c\min\{1,dM/\sqrt K\}$.
\end{proof}

Since $K$-coordinate marginal agreement implies equality of mixed
moments through total degree $K$, Proposition~\ref{prop:gaussian-lower}
matches the order $\min\{1,M/\sqrt K\}$ in
Theorem~\ref{thm:gaussian-moments} and Corollary~\ref{cor:gaussian}
for fixed $d$.

\section*{Use of AI and verification}
Several combinatorial identities, including the summation-by-parts
identity for alternating binomial sums in Section~\ref{sec:lower},
were verified with Lean~4.

Using GPT-6.3 Astra, the authors explored
different proof strategies and constructed counterexamples to
intermediate conjectures.

\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}